\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Which binary cubics decide the halting problem?},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries Which binary cubics decide the halting problem?}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 26 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a decidable ring of algebraic integers over
which a fixed nodal cubic with one varying prime coefficient
detects the halting problem. The same prime works in ternary
and quaternary quadratic cones. We decide all binary cubics
outside the class with one puncture and a nonsplit affine
node excluded from the ring. The proof descends points
along orders, using finite adelic approximation for a torus
to treat singular curves with two punctures. All residue
rings admit a uniform first-order decision algorithm.
Passing to the integral closure makes a single test for a
square root of minus one modulo a prime undecidable.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying few-variable equations and their
extensions and supplied earlier manuscripts. OpenAI's Codex
agents developed the mathematical arguments, wrote the text
and ran finite checks. The deductions here have not undergone
external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

How low can one place the boundary of Hilbert's tenth problem
over a ring in which univariate equations are decidable?
Write \(\mathscr H_{m,d}(R)\) for the existence problem over
\(R\) for one integer polynomial of total degree at most \(d\)
in at most \(m\) variables. All subrings contain one.
An algebraic field or ring is called decidable here if membership
in a fixed effective algebraic closure of \(\Q\) is decidable.
Effective Northcott means that one can list all elements
of absolute multiplicative Weil height at most any given
positive integer.

\begin{restated}{th:cubic154}
There exists a computable totally real algebraic field \(K\)
of infinite degree with the following properties.
For every number field \(F\), the compositum \(FK\) has
effective Northcott. For every subring \(R\subseteq FK\)
whose fraction field \(L\) has infinite degree over \(\Q\),
the halting problem is truth-table reducible to
\(\mathscr H_{2,3}(R)\) with at most three queries.
The queries use only smooth conics and geometrically integral
nodal cubics. The reduction may depend on \(R\).

If \(R\) has decidable membership, one query suffices.
For \(R\subseteq\mathcal O_{FK}\) one computable sequence
of nodal cubics works on all these rings, up to an effective
finite prefix depending only on \(F\). Every solution of
these cubics in the indicated rings is smooth. For \(F=\Q\)
there is no exceptional prefix.
\end{restated}
\begin{restated}{th:threshold154}
There is a decidable unital subring \(R_*\subseteq\mathcal O_K\)
with fraction field \(K\) from Theorem~\ref{th:cubic154}
such that, for \(m,d\ge1\), the problem
\(\mathscr H_{m,d}(R_*)\) is decidable exactly when
\[
                m=1,\qquad d=1,\qquad
                   \text{or}\qquad (m,d)=(2,2)
\]
where the alternatives are inclusive. In all remaining cases
it is many-one complete among computably enumerable sets.
The decision procedures in the first two cases are uniform
in the unrestricted parameter.
\end{restated}
\begin{restated}{th:quadric154}
One can choose the same ring \(R_*\) in
Theorem~\ref{th:threshold154} so that the existence of a zero
is uniformly decidable for all integer quadratic equations
of arbitrary arity outside the following class:
after removing unused linear directions the equation is
\[
                     q(x-v)=0,
\]
where \(q\) is nondegenerate, indefinite over \(\mathbb R\),
of rank three or four, and the rational vertex \(v\)
does not belong to \(R_*^{\operatorname{rank}q}\).
In particular every geometrically smooth affine quadric
is covered by the algorithm.

Within the exceptional class the problem is many-one
complete in each of ranks three and four separately,
even with exactly that many variables and fixed vertex
\((-1/2,0,\ldots,0)\). Every \(R_*\)-point of these examples
is smooth.
\end{restated}

Davis, Putnam and Robinson~\cite{DPR} and
Matiyasevich~\cite{Mat} proved undecidability over the
ordinary integers with no variable bound. Sun and Xie
\cite{SX} report five integer unknowns and a mixed problem
with four unknowns. The ring constructed here has infinite
degree and the proofs do not use their representation.
Shlapentokh~\cite{Shlap153} obtained undecidability over
rings in infinite algebraic extensions using elliptic curves
retaining their rank. Ganz~\cite[Theorem~5.2]{Ganz153}
describes degree pairs over algebraic fields, including
a computable field with decidable univariate root set and
a complete problem on systems of ternary quadratics.
We consider single equations. On our ring the two minimal
undecidable pairs of bounds are \((2,3)\) and \((3,2)\).
On the full fraction field binary quadratics themselves
are already undecidable.

To see why the ring matters, suppose the odd primes of
\(b\) remain nonunits. The curve
\[
                     X^2=(2Y-1)^2(bY+r)
\]
has a rational node, excluded from every ring of algebraic
integers. Elsewhere it is parametrized by \(t^2=bY+r\).
At a prime of \(b\) where \(r\) is a nonsquare, a split
completion excludes every integral point. An unramified
quadratic completion permits the parameter to approach a
branch of the node. These approximations can meet the
congruences defining an arbitrarily small order.

The last four sections refine this distinction.
Theorem~\ref{th:prime155} uses the same input prime in three
equations. For one of them the underlying affine curve
over \(\Q\) is fixed. The arithmetic of its embedding
determines membership in the ring. We ask which other
curves can exhibit this behavior. Schmidt's effective bound
for genus one \cite{Schmidt155} settles a finite layer in
that case. With two punctures in genus zero, local limits
can pass through different branches of singular points.
A theorem of Liu and Xu on finite subsets of tori
\cite{LX155} forces the resulting ratios to agree globally.

\begin{restated}{th:class155}
There is a choice of the decidable ring \(R_*\) in
Theorems~\ref{th:threshold154} and~\ref{th:quadric154}
with all the following properties.
\begin{enumerate}
\item For affine curves over \(K\) of genus zero or one,
existence over \(R_*\) is decidable under the branch
hypothesis of Theorem~\ref{th:descent155}. This hypothesis
is imposed only for a rational curve with one puncture.
For genus one or at least three punctures in this range
one can list the entire finite set of \(R_*\)-points.
\item For one integer polynomial in two variables of degree
at most three, existence over \(R_*\) is decidable outside
the following class. The curve is a geometrically integral
cubic with one puncture and a nonsplit affine node whose
coordinates are not both in \(\Z\).
\item For a finite system of integer polynomials in three
variables of degree at most two and with no nonconstant
common factor, existence over \(R_*\) is decidable outside
the following class. Its zero set contains a geometrically
integral degree-four curve with one puncture and a nonsplit
affine node whose coordinates are not all in \(\Z\).
\end{enumerate}
Both exceptional classes have many-one complete existence
problems. In each class this already holds with the same
fixed pair of conjugate branches over \(\Q(\sqrt{-1})\)
in the parametrization and no singular point in the ring.
\end{restated}
\begin{restated}{th:res155}
The ring \(R_*\) of Theorem~\ref{th:class155} can be
chosen so that the full first-order theory of
\(R_*/nR_*\), with parameters given by representatives
in \(R_*\), is decidable uniformly in \(n\ge1\).
In its integral closure \(\mathcal O_K\), even the single
test
\[
          t^2=-1\quad\text{in }\mathcal O_K/p\mathcal O_K
\]
is many-one complete as \(p\) ranges over primes
\(-1\bmod 40\). For each such \(p\) this test is equivalent
to \(C_p(R_*)\ne\varnothing\). For all the primes on
the encoding list \(p_i'\), the test over \(R_*/p_i'R_*\)
itself always has a negative answer.
\end{restated}

We first give the construction of simultaneous integral
points and the subfield argument for conics. The specialization
is related to Moret-Bailly's local method \cite{Conrad153}
and to Kadets's symmetric specializations \cite{Kadets153}.
The arbitrary-subring argument for quartics introduces the
denominator calculation used again in the cubic case.
Section~\ref{sec:cubic154} adds local conditions to the same
construction. Section~\ref{sec:ray154} proves that failure to
reach a subring on even one suitable conic supplies a sequence
of nonunits. Section~\ref{sec:threshold154} uses
Chevalley's theorem on units to keep negative answers to
binary quadratic tests unchanged when enlarging an order.
We then apply integral strong approximation
\cite[Theorems~6.1 and 6.3]{CTX154}. An even extension
annuls the local symbol sum for smooth ternary quadrics.
The singular examples instead detect the isotropy of
a form over the whole tower.

\section{Simultaneous integral points on binary quadrics}
\label{sec:sim153}

We want both coordinates of each of finitely many points to be
integral in a single totally real field. We obtain the second
coordinates by translating one algebraic integer \(t\). The first
coordinates are then integral over \(\mathbb Z[t]\). The main
issue is to make them belong to \(\mathbb Q(t)\) while retaining
control of its normal closure.

\begin{proposition}\label{prop:sim153}
Let \(b_i,r_i\) be positive integers for \(1\le i\le s\), with
\(s\ge0\). Let \(\Sigma\) be a finite set of primes such that
for every \(v\in\Sigma\) and every \(i\) there is a
\(y\in\mathbb Z_v\) with \(b_i+r_i y^2\) a nonzero square in
\(\mathbb Q_v\). Fix a finite Galois extension
\(M/\mathbb Q\), an integer \(m\ge5\) and an integer \(B>0\).
Put \(d:=m2^s\). One can effectively find a totally real field
\(H=\mathbb Q(t)\) of degree \(d\), integers \(c_i\), and
\(t,x_1,\ldots,x_s\in\mathcal O_H\) satisfying
\[
                 x_i^2=b_i+r_i(t-c_i)^2\qquad (1\le i\le s).
\]
Every prime of \(\Sigma\) splits completely in \(H\).
The normal closure of \(H\) has group \(S_d\) and is linearly
disjoint from \(M\). Some odd prime \(\ell>B\) splits completely
in \(M\) and occurs to exponent one in the discriminant of \(H\).
\end{proposition}

\begin{proof}
Choose distinct integers \(c_i\) so that each
\(b_i+r_i c_i^2\) is a nonzero square at all places in
\(\Sigma\). This follows by the Chinese remainder theorem since
nonzero squares form an open set in each local field. Put
\[
 h_i(T):=b_i+r_i(T-c_i)^2,\qquad
 C:\quad X_i^2=h_i(T)\quad(1\le i\le s).
\]
The two zeros of \(h_i\) are simple and have real part \(c_i\).
The zero sets are pairwise disjoint. Taking valuations at these
zeros shows that the square classes of the \(h_i\) are
independent over \(\overline{\mathbb Q}(T)\).
The coordinate ring is free over the polynomial ring in \(T\)
with basis \(X_I:=\prod_{i\in I}X_i\) for
\(I\subseteq\{1,\ldots,s\}\). After extension of constants to
\(\overline{\mathbb Q}\), localization at the generic point of the
line gives a field. Thus \(C\) is geometrically integral. It is
smooth by the Jacobian criterion, since at most one \(X_i\)
vanishes at any point and then \(h_i'(T)\ne0\).

\paragraph{A family of monic polynomials.}
Use independent parameters \(\mathbf a=(a_{u,I})\) and form
\[
 f_{\mathbf a}:=T^m+\sum_{u+|I|<m} a_{u,I}T^u X_I,\qquad
 P_{\mathbf a}(T):=\prod_{\epsilon\in\{1,-1\}^s}
             f_{\mathbf a}(T,\epsilon_1 X_1,\ldots,\epsilon_s X_s),
\]
where \(u\ge0\). The product is invariant under all sign changes,
so \(P_{\mathbf a}\in\mathbb Z[\mathbf a,T]\). Substituting
\(X_i^2=h_i(T)\) does not increase total degree in \(T,\mathbf X\).
Only the product of the leading terms reaches degree \(d\), so the
polynomial is monic. It is also the determinant of multiplication by
\(f_{\mathbf a}\) on the displayed free module. Hence the multiplicity
of a root \(t_0\) is the sum of the orders of vanishing of
\(f_{\mathbf a}\) at the points above \(t_0\). Indeed, over the
local ring of the line at \(t_0\) the valuation of this determinant
is the length of the cokernel, which is the sum of the local lengths
on the smooth curve over an algebraic closure.

Work over \(\overline{\mathbb Q}\) and write \(n\) for the
dimension of the parameter space. The variable terms span the
restrictions of all ambient polynomials of degree at most three,
by reduction of the squares. They can prescribe arbitrary jets
of total length at most four at distinct points. In fact a general
linear function separates the specified points and has nonzero
differential on the tangent line at each. Hermite interpolation
in this function suffices.

A double zero at a given point imposes two independent conditions.
Varying the point gives an incidence variety of dimension at most
\(n-1\). Two distinct zeros with the same \(T\)-coordinate also
impose two conditions, and the pairs vary in dimension at most
one because \(C\to\mathbb A^1\) is finite. Excluding the closures
of both images proves that the general polynomial has \(d\)
simple roots. Throughout the squarefree open set, each root comes
from a unique zero on \(C\).

\paragraph{The permutation group.}
The incidence variety of ordered pairs of distinct zeros is
irreducible. Over the complement of the diagonal in \(C\times C\)
it is an affine bundle of rank \(n-2\), by independence of the two
evaluations. Restricting to the nonempty squarefree open set thus
gives a transitive action on ordered pairs of distinct roots of the
generic polynomial. Indeed the components dominating the parameter
space correspond to the orbits on the geometric generic fibre.

Fix a geometric point \(P\) above \(T=0\). All \(X_i(P)\ne0\), so
\(T\) is a local parameter. Impose a double zero at \(P\). In this
affine subspace of codimension two a general section has exactly
that double zero, with all remaining zeros simple and all distinct
points of its zero set having distinct projections. A triple zero at
\(P\) costs one more condition. A double zero elsewhere, or a pair
of distinct further zeros above the same \(T\), costs two more
conditions with at most one moving parameter. A further zero above
\(0\) costs one condition with finitely many choices. The jet
calculation proves each count. Choose one such section over
\(\overline{\mathbb Q}\), with coefficients \(\mathbf a^0\).
Its polynomial has a double root at \(0\), and
\[
          \frac{\partial P_{\mathbf a}(0)}
               {\partial a_{0,\varnothing}}\bigg|_{\mathbf a^0}
                    \ne0,
\]
since exactly one factor over \(0\) vanishes. Varying just this
constant coefficient around a small complex circle interchanges
two roots and fixes all others. Indeed the simple roots vary
holomorphically and the remaining monic quadratic has discriminant
with a simple zero at the centre. This gives a transposition in
geometric monodromy. Double transitivity now gives \(S_d\), for
both the geometric and the arithmetic group.

\paragraph{Local conditions on the coefficients.}
By Hilbert irreducibility \cite[Chapter~3]{SerreSim153} there is
a rational specialization with group \(S_d\). By Chebotarev
choose two distinct primes outside \(\Sigma\), avoiding its
denominators and discriminant, where its squarefree factorization
types are \((d)\) and \((d-1,1)\), respectively. Fix the coefficient
residues of this specialization at these primes.

Choose an odd prime \(\ell>B\) outside these primes and \(\Sigma\)
splitting completely in a finite Galois extension containing \(M\)
and the entries of \(\mathbf a^0\). Avoid the finitely many bad
reductions of the double root construction. Thus, reducing at one
place over \(\ell\), the polynomial is \(T^2\) times a squarefree
polynomial prime to \(T\), and the displayed derivative is a unit.
Lift the parameters modulo \(\ell^2\), adjusting the constant
coefficient to make \(P_{\mathbf a}(0)\equiv\ell\bmod\ell^2\).
Hensel factorization then gives one quadratic reducing to \(T^2\)
and an unramified complementary factor. The quadratic is Eisenstein
and its discriminant has valuation one, since \(\ell\) is odd.
Thus inertia acts by a transposition. The discriminant of the
whole polynomial has valuation one, since the resultant of the
two factors is a unit.

For each \(v\in\Sigma\), take distinct \(t_1,\ldots,t_m\in
\mathbb Z_v\) sufficiently close to zero that all \(h_i(t_j)\)
are nonzero squares. The section \(\prod_j(T-t_j)\) has \(d\)
simple rational zeros on the curve over \(\mathbb Q_v\). At this
stage several zeros may project to the same \(T\). The implicit
function theorem on the curve preserves the \(d\) distinct local
points under small coefficient perturbations. Within that open
neighbourhood avoid the proper algebraic locus
\(\operatorname{disc}(P_{\mathbf a})=0\). The resulting polynomial
has \(d\) distinct roots over \(\mathbb Q_v\). This persists on a
residue class modulo a sufficiently high power of \(v\).

\paragraph{Real roots and integrality.}
Combine the finite congruences into one residue class for each
coefficient. For a large positive integer \(R\), start with
\(\prod_{j=1}^m(T-jR)\) and change each variable coefficient,
including the initially zero ones, by a bounded integer to meet
its class. The bound is independent of \(R\). On each of the
\(2^s\) real branches \(X_i=\pm\sqrt{h_i(T)}\), substitution of
\(T=Ru\) gives, uniformly on compact intervals,
\[
             R^{-m} f_{\mathbf a}
                  =\prod_{j=1}^m(u-j)+O(R^{-1}).
\]
Every term in the perturbation has total degree at most \(m-1\).
The sign changes on the intervals \([j-1/4,j+1/4]\) give at least
\(m\) distinct points on each branch. The squarefree reduction
at the first auxiliary prime ensures that all these points have
distinct projections. Hence all \(d\) roots are real.

The two factorization types give a transitive group containing
a \((d-1)\)-cycle, hence a doubly transitive group. Together with
inertia at \(\ell\) this gives \(S_d\). The intersection of the
splitting field with \(M\) is Galois and unramified at \(\ell\).
Its fixing subgroup contains the transposition and consequently
all its conjugates, so the intersection is \(\mathbb Q\).
For any root \(t\) put \(H:=\mathbb Q(t)\). The discriminant
valuation one at \(\ell\) passes to the field discriminant by the
index formula. The unique zero of \(f_{\mathbf a}\) above \(t\)
is fixed by the absolute Galois group of \(H\). Thus all \(x_i\)
belong to \(H\), and they are integral since \(t\) is integral
and their defining equations are monic.

For effectivity one can enumerate integral shifts and coefficient
tuples together with the three auxiliary primes. Check the
factorization types, the double root reduction and valuation of
the constant term at \(\ell\), splitting of \(\ell\) in \(M\),
complete local splitting at \(\Sigma\), and the real root count.
These are finite tests on number fields and polynomials.
The existence proof guarantees termination.
\end{proof}

For the applications \(b_i=p_iq_i\). If \(v\nmid 2b_i r_i\),
the local hypothesis follows already over the residue field.
The equation \(x^2-r_i y^2=b_i\) has \(v-1\) solutions when
\(r_i\) is a square and \(v+1\) otherwise, by the split or
nonsplit norm map. For \(v\ge5\) we may avoid \(x=0\) and then
lift by Hensel's lemma. For \(v=3\) one may first lift a smooth
point and move slightly on the local curve to avoid \(x=0\).
One may repeat Proposition~\ref{prop:sim153} any finite number of
times, adjoining each new normal closure to \(M\) before the
next application. This preserves all the required splitting
conditions and makes the new closures jointly linearly disjoint.
For nonsquare \(r_i\), multiplication of \(x_i+(t-c_i)\sqrt{r_i}\)
by powers of a norm-one Pell unit greater than one gives
infinitely many distinct integral points on the individual conic.

\begin{remark}\label{rem:height153}
The prime \(\ell\) gives an effective height bound. Suppose
\(K_j\) is the compositum through stage \(j\), starting at
\(K_0=\mathbb Q\), and the previous normal closures lie in \(M\).
Write \(D_j:=[K_j:\mathbb Q]\) and \(H_{\rm abs}\) for absolute
multiplicative Weil height. Take
\[
                  \ell>(2j^2)^{D_j(D_j-1)}.
\]
Every \(\alpha\in K_j\setminus K_{j-1}\) generates over
\(\mathbb Q\) a field containing the new factor. Indeed the
fixing subgroup of \(\alpha\) in the product of the symmetric
groups contains the product of the point stabilizers. Its projection
to the last factor contains \(S_{d-1}\). If the projection were
\(S_d\), conjugating the last point stabilizer inside the subgroup
would give the whole last factor, which would put \(\alpha\) in
\(K_{j-1}\). Thus the projection equals \(S_{d-1}\) by maximality,
as claimed.

In particular \(\ell\) ramifies in \(\mathbb Q(\alpha)\). It must
divide the discriminant of the primitive integral minimal polynomial
\(P\) of \(\alpha\), even when \(P\) is nonmonic. Otherwise its
homogenization would have distinct projective roots modulo \(\ell\)
over an algebraic closure. All would lift over an unramified
extension by Hensel's lemma in the two affine charts. For
\(n:=\deg P\), bounding each difference of two roots by twice
the product of their maxima with one gives
\[
 \ell\le|\operatorname{disc}P|
      \le 2^{n(n-1)}H_{\rm abs}(\alpha)^{2n(n-1)}.
\]
Here the leading coefficient contributes its absolute value to
the power \(2n-2\), exactly as in the height formula.
Hence \(H_{\rm abs}(\alpha)>j\). A given integral height bound
therefore reduces the search to a computable finite stage. Within
that stage the degree and height bounds give explicit coefficient
bounds on primitive minimal polynomials by the elementary symmetric
functions of their roots.
\end{remark}

\begin{example}\label{ex:sim153}
Take \(s=1\), \(m=5\), \(b_1=5\cdot7\), \(r_1=17\),
\(c_1=0\), \(\Sigma=\{43\}\) and \(M=\mathbb Q(\sqrt2)\).
The section \(g(T)-X_1\) gives the polynomial
\[
       g(T):=T^5-26T^3+108T+43,\qquad
       P(T):=g(T)^2-17T^2-35.
\]
At the six arguments \(-5,-4,-1,1,4,5\), the values of \(g\)
are \(-372,251,-40,126,-165,458\), respectively.
Their absolute values exceed \(\sqrt{17T^2+35}\) at the
corresponding arguments. Hence each of the five intervening
intervals contains a zero of each of \(g(T)\pm\sqrt{17T^2+35}\).
All ten roots of \(P\) are real and distinct.

The squarefree factor degrees modulo \(79\) and \(31\) are
\((10)\) and \((1,9)\). Modulo \(43\) the roots are
\(\pm1,\pm4,\pm14,\pm16,\pm20\).
Moreover,
\[
       \gcd_{\mathbb F_{23}[T]}(P,P')=T-1,\qquad
       \operatorname{disc}(P)\equiv23\pmod{23^2}.
\]
Thus \(23\) has discriminant exponent one in the root field
and gives an inertia transposition. Together with the two cycle
types this gives \(S_{10}\). Since \(5^2\equiv2\bmod23\),
the normal closure is linearly disjoint from \(M\).
The script \texttt{simcheck153.py} verifies the factor degrees
by computing \(\deg\gcd(P,T^{v^j}-T)\) over \(\mathbb F_v\)
and the discriminant by an integer Sylvester determinant.

For any root \(t\), the pair \((g(t),t)\) is integral in
\(\mathbb Q(t)\) and satisfies \(x^2-17y^2=35\).
Over \(\mathbb Q_5\) and \(\mathbb Q_7\) the left side, when
nonzero, has even valuation since \(17\) is a nonsquare unit.
In the root field the corresponding residue degrees are
\((2,4,4)\) and \((2,8)\), respectively.
\end{example}

\section[Subfields of infinite degree]{Equations over subfields of infinite degree}
\label{sec:hereditary153}

Work inside a fixed effective algebraic closure of \(\Q\).
All subrings contain one. A coefficient map assigns a polynomial
to an input by a terminating algorithm. It need not depend
polynomially on the input. Write \(\mathcal O_L\) for the
integral closure of \(\Z\) in \(L\). We say a field has the
effective Northcott property if we can list all of its elements
of absolute multiplicative Weil height at most \(B\) on input
\(B\in\Z_{>0}\).

\begin{theorem}\label{th:hereditary153}
Given an enumeration of any computably enumerable set
\(W\subseteq\Z_{>0}\), one can construct a totally real
infinite algebraic extension \(K/\Q\) with decidable membership
and computable lists of primes \(p_i,q_i,r_i,a_i,s_i\).
Put \(b_i=p_i q_i\). For every number field \(F\) the field
\(FK\) has the effective Northcott property, uniformly in \(F\).
Let \(L\) be any intermediate field of \(FK/\Q\)
of infinite degree over \(\Q\). For all \(i\) beyond a
computable bound depending only on \(F\), the following hold.
\begin{enumerate}
\item For every \(\mathcal O_{K\cap L}\subseteq R\subseteq L\),
\[
 i\in W\quad\Longleftrightarrow\quad
             x^2-r_i y^2=b_i\quad\text{for some }x,y\in R .
\]
When \(i\in W\) there are infinitely many integral points
already in each sufficiently late factor field contained in \(L\).
The same equivalence holds for the smooth hypersurfaces
\begin{equation}\label{eq:smooth153}
\begin{aligned}
 x^2-r_i y^2&=b_i(1-r_i z^2),\\
 x^2-r_i y^2&=b_i(1+p_i^2 D^2),\qquad
                     D=z^2\ \text{or}\ z^2-r_i w^2 .
\end{aligned}
\end{equation}
\item For every subring \(R\) of \(L\) with fraction field \(L\)
and each choice \(h=z^2-s_i\) or \(h=z^2-a_iw^2-s_i\),
\begin{equation}\label{eq:any153}
 i\in W\quad\Longleftrightarrow\quad
     x^2-r_i y^2=b_i h^2\quad\text{is soluble over }R.
\end{equation}
Every \(L\)-point is smooth, although the hypersurfaces have
geometric singularities. On affirmative inputs the points
over every such \(R\) are Zariski dense.
\end{enumerate}
All the displayed varieties are geometrically integral and
use every indicated variable. For \(F=\Q\) there are no
exceptional indices. These statements also cover every finite
extension of any subfield of \(K\) of infinite degree, by taking \(F\)
generated by the finitely many algebraic generators adjoined.
\end{theorem}

The factor fields are the \(H_j\) constructed below.
Take \(W\) many-one complete. On computably enumerable domains
the corresponding restricted existence problems are computably
enumerable complete, since changing finitely many answers preserves
this property. On arbitrary domains the indicated index sets
still differ from \(W\) by finite sets. We make no general
enumerability assertion for their full Diophantine problems.

\begin{example}\label{ex:order153}
In Example~\ref{ex:sim153} take \(p=5,q=7,r=17,a=43,s=29\).
Then \(29\equiv4\bmod5,\ 29\equiv1\bmod7\), and
\(29^{21}\equiv-1\bmod43\). Thus \(h=8^2-29=35\) gives
\[
              (x,y,z)=(35g(t),35t,8),\qquad
                    x^2-17y^2=35^3
\]
in the smaller order \(\Z+35\mathcal O_{\Q(t)}\).
Taking \(w=0\) gives the other lift in \eqref{eq:any153}.
The unscaled conic has no point in this order. Indeed, for coordinates
\(x=x_0+5u,\ y=y_0+5v\) with rational integers \(x_0,y_0\)
and integral \(u,v\), reduction modulo five first forces
\(5\mid x_0,y_0\). The left side would then belong to
\(25\mathcal O_{\Q(t)}\), whereas \(35\) does not.
\end{example}

\subsection{The primes and the fields}

Enumerate finite Galois extensions \(M_j^0\) of \(\Q\) in
an increasing sequence starting with \(\Q\) and exhausting
\(\overline{\Q}\), by adjoining splitting fields of
successively listed polynomials. Take finite sets
\(W_j\subseteq\{1,\ldots,j\}\) increasing effectively to \(W\).
At step \(j\), let \(M_j\) be the compositum of \(M_j^0\)
and the normal closures of all earlier factor fields.
By Chebotarev choose distinct primes \(p_j,q_j,a_j>3\)
split completely in \(M_j\). Take all five
lists pairwise disjoint without repetitions, avoiding all
previously chosen entries. By the Chinese remainder theorem
and Dirichlet's theorem choose primes satisfying
\begin{equation}\label{eq:label153}
 r_j\equiv1\bmod 8,\quad
 \left(\frac{r_j}{p_j}\right)=\left(\frac{r_j}{q_j}\right)=-1,
 \qquad
 \left(\frac{s_j}{p_j}\right)=\left(\frac{s_j}{q_j}\right)=1,\quad
 \left(\frac{s_j}{a_j}\right)=-1 .
\end{equation}
Take \(r_j,s_j>3\). All these choices are finite searches.

Apply Proposition~\ref{prop:sim153} to the conics with
\(i\in W_j\), with \(M=M_j\), and with
\[
 \Sigma_j=\{a_i:i\le j\}\ \cup\
      \{p_i,q_i:i\le j,\ i\notin W_j\}.
\]
The primes in \(\Sigma_j\) are prime to \(2b_i r_i\) for
each conic on the list, as required. Use \(m=6\), even when
the list is empty. Write \(d_j=6\cdot 2^{|W_j|}\) and
\(D_j=[M_j:\Q]d_j\). Require the auxiliary ramified prime
to satisfy
\[
                   \ell_j>(2j^2)^{D_j(D_j-1)} .
\]
Let \(H_j\) be the field found by the proposition.
Fix one embedding effectively and put
\(K_j=H_1\cdots H_j,\ K_0=\Q,\ K=\bigcup_j K_j\).
All \(H_j\) are totally real. Their normal closures have
groups \(S_{d_j}\) and are jointly linearly disjoint.
The choices use only the finite approximations \(W_j\).

\subsection{Which factors occur in a subfield?}

Choose \(n\) effectively with \(F\subseteq M_n^0\).
For \(F=\Q\) take \(n=1\). At any level \(j\ge n\)
work in the Galois extension with group
\[
   \operatorname{Gal}(M_n/\Q)\times
                   \prod_{n\le k\le j} S_{d_k}
\]
obtained by adjoining to \(M_n\) the indicated normal closures.
The subgroup fixing a subfield of \(FK_j\) contains
each individual point stabilizer \(S_{d_k-1}\) in its
own factor. Its projection there is either the stabilizer
or the full symmetric group. In the latter case conjugating
the stabilizer by elements of the subgroup puts the whole
individual symmetric group in the subgroup. In the former
case the fixed field contains \(H_k\). These statements use
maximality of a point stabilizer and the fact that its
conjugates generate the symmetric group for \(d_k\ge3\).
Removing the individual factors leaves only a subgroup of
the first group. Its fixed field in \(M_n\) lies in
\(FK_{n-1}=M_n\cap FK_j\). Applying this argument to
\(L\cap FK_j\) and taking the union gives
\begin{equation}\label{eq:subfields153}
       L=(L\cap FK_{n-1})\,\prod_{k\in I}H_k,\qquad
       I=\{k\ge n:H_k\subseteq L\}.
\end{equation}
The product denotes the compositum. In particular \(I\)
is infinite. When \(F=\Q\) every subfield of \(K\) is
the compositum of a unique subset of the factors.

Applying the argument to \(\Q(\alpha)\) for
\(\alpha\in FK_j\setminus FK_{j-1}\) with \(j\ge n\)
shows \(H_j\subseteq\Q(\alpha)\).
The discriminant argument of Remark~\ref{rem:height153}
works with upper degree bound \(D_j\), so
\(H_{\rm abs}(\alpha)>j\). The list for height at most
\(B\) is therefore obtained inside \(FK_{\max(n,B)}\).
This gives effective Northcott and decidable membership for
\(FK\) and \(\mathcal O_{FK}\), by taking a computable
upper bound on the height of the element in question.
The tests are uniform in \(F\).

\subsection{The two local obstructions}

If \(i\ge n\) and \(i\notin W\), both \(p_i,q_i\) split
completely in \(F\) and every \(H_j\). They split in the
old fields by choice and in all later ones by \(\Sigma_j\).
In the same way \(a_i\) splits in all of them regardless of
membership. Every finite tuple of elements of \(FK\) may
therefore be viewed in \(\Q_{a_i}\), and for a negative
input also in \(\Q_{p_i}\).

At \(p=p_i\) the valuation of \(x^2-r_i y^2\) is even
whenever this value is nonzero. In fact it equals
\(2\min(v_p(x),v_p(y))\). This excludes \(b_i\) as well as
\(b_i(1-r_i z^2)\). For the last two varieties in
\eqref{eq:smooth153}, the valuation of \(D\), when nonzero,
is even. The terms \(1,p^2D^2\) have distinct even valuations,
so the right side again has odd valuation. Finally at \(a_i\)
the equation \(z^2-a_iw^2=s_i\) is impossible. The two
valuations on the left have different parity for nonzero terms,
forcing both coordinates to be integral and \(s_i\) to be square
modulo \(a_i\). This also excludes \(z^2=s_i\). Thus in
\eqref{eq:any153} we always have \(h\ne0\) and may divide
by \(h^2\).

If \(i\in W\), every sufficiently late factor contains
an integral solution of the binary equation. There are
infinitely many such factors in \(L\) by \eqref{eq:subfields153}.
The other equations in part~(i) admit these solutions with
all extra coordinates zero. Over the algebraic closure,
each equation becomes \(UV=g\) in two of its variables
with \(g\) a nonzero polynomial in the others. This proves
geometric integrality. For \eqref{eq:smooth153}, a singular
point would have \(U=V=0\) and be a critical zero of the
right side, which is impossible by differentiation.
For \eqref{eq:any153} the geometric singular locus is
\(x=y=h=0\) and has no \(L\)-point for \(i\ge n\).
The partial derivatives of each polynomial are linearly
independent over the constants, as seen by their monomials.

It remains to handle a subring that may lack the integral
solutions just constructed. This requires the extra factor
\(h\).

\section[Denominators in arbitrary subrings]{Choosing denominators to reach an arbitrary subring}
\label{sec:orders153}

A given subring can impose different congruences in every
number field. We first move a point on a norm conic so that
all its new denominators occur where \(s_i\) has a square
root. Passage to a second factor cancels the one reciprocity
condition in this construction.

\begin{lemma}\label{lem:ray153}
Let \(A'/A\) be an extension of number fields of even degree,
\(s\in A^\times\), and \(S\) a finite set of places of \(A\)
containing the infinite places and those above two and the
zeros and poles of \(s\). Prescribe \(u_v\in A_v^\times\)
for \(v\in S\). There is a \(u\in (A')^\times\) arbitrarily
close to \(u_v\) at all finite places above \(v\in S\),
simultaneously, with the prescribed signs at real places,
whose fractional ideal away from \(S\) is one prime
\(\mathfrak P\) at which \(s\) is a square. This prime can
avoid any prescribed finite list.
\end{lemma}
\begin{proof}
We use ray class fields as in \cite{CFT153}.
Write \(S'\) for all places over \(S\). First choose
\(u_0\in A^\times\) by weak approximation over \(A\),
to the required finite precisions and with the real signs.
Let \(J_0\) be the part of \((u_0)\) away from \(S\).
Write \(\chi,\chi'\) for the quadratic Artin characters
of adjoining \(\sqrt s\) to \(A,A'\), taking the trivial
character in the split case. Both are unramified outside
the indicated sets. For \(J=J_0\mathcal O_{A'}\),
\[
                \chi'(J)=\chi(J_0)^{[A':A]}=1 .
\]
Indeed at \(w\mid v\) outside \(S\), the Frobenius on the
square root is raised to the residue degree \(f_{w/v}\),
and ideal extension raises the prime to the ramification
index \(e_{w/v}\). Now sum \(e_{w/v}f_{w/v}\) over \(w\mid v\).

Choose a ray modulus supported on \(S'\), containing the
conductor, with the finite exponents sufficiently large for
the desired precision and all real places included.
Chebotarev in the ray class field gives a prime
\(\mathfrak P\) outside \(S'\) in the class of \(J\), avoiding
the given list. It splits in the quadratic algebra, and
\(\mathfrak P J^{-1}=(v_0)\) with \(v_0\) congruent to one at
the finite places of the modulus and positive at the real places.

Take \(u=u_0v_0\). The ray condition preserves the
finite approximations and the real signs.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:hereditary153}]
Fix \(i\in W,\ i\ge n\), and abbreviate \(b=b_i,\ r=r_i,\ s=s_i\).
Choose \(H=H_j\subset L\) containing an integral solution of
\(x^2-r y^2=b\) and another factor \(H_k\subset L\) with \(k>j\).
Put \(H'=HH_k\), \(A=H(\sqrt r)\), \(A'=H'(\sqrt r)\).
There is no quadratic subfield in \(K\) by
\eqref{eq:subfields153} with \(F=\Q\), since every single
factor has degree at least six. In particular both quadratic
extensions are fields and \([A':A]=[H':H]=d_k\) is even.
Write \(\sigma\) for the automorphism changing the sign of
\(\sqrt r\) over \(H'\). The integral point gives
\(\beta\in\mathcal O_A\) of norm \(b\) over \(H\).

There exists an integer \(m\ge1\) such that
\(\Z+m\mathcal O_{H'}\subseteq R\).
Indeed write each element of an integral basis as a fraction
of elements of \(R\). The inverse of each nonzero denominator
is a rational polynomial in that denominator. Clearing the
rational coefficients gives \(m\). We choose \(m\) only after
both factors have been fixed.

For every rational prime \(l\notin\{p_i,q_i\}\) there is
an integral solution \((x_l,y_l)\) over \(\Z_l\) of the
norm equation. At two \(r\) is a square unit and the pair of
factors \(1,b\) gives integral coordinates since \(b\) is odd.
At \(r\), quadratic reciprocity and \eqref{eq:label153}
give \((b/r)=1\), so we may take \(y_r=0\). At all other
such primes use the split algebra or surjectivity of the
unramified norm on units.

Let \(S\) contain all infinite places and precisely the
finite places of \(A\) above the primes dividing \(2mrsb\).
At every place of \(H\) over one of these rational primes
\(l\nmid b\), prescribe a multiplier \(u_v\) in the local
quadratic algebra with
\[
          \beta\,u_v/\sigma(u_v)=x_l+y_l\sqrt r .
\]
This is Hilbert's Theorem 90, also in the split algebra,
since the quotient by \(\beta\) has norm one.
These prescriptions give one component at each corresponding
place of \(A\). At places above \(b\) and at infinity use one.
Apply Lemma~\ref{lem:ray153} and write
\[
     \gamma=\beta u/\sigma(u)=x_0+y_0\sqrt r,\qquad
                              x_0,y_0\in H'.
\]
Use precision high enough that at the specified finite
places over \(l\nmid b\) both coefficients are integral and
agree with \(x_l,y_l\) modulo \(m\). At places over \(b\)
make them integral by closeness to the original point.
The coordinate maps on the quadratic algebra are continuous,
so the precision can also accommodate primes dividing \(2r\).

Away from \(S\), the basis \(1,\sqrt r\) has unit
discriminant. A denominator in either coordinate can occur
only below \(\mathfrak P\) or \(\sigma\mathfrak P\).
If \(\sigma\mathfrak P=\mathfrak P\), the valuations in the
quotient cancel. Otherwise the prime of \(H'\) below
\(\mathfrak P\) splits in \(A'\), so its completion already
contains a square root of \(s\). This last inference uses
the equality of the two completions at a split prime.

Choose \(z\in\mathcal O_{H'}\) by the Chinese remainder theorem.
At each possible denominator prime make \(z^2-s\) sufficiently
divisible to clear the two denominators. Above each rational
\(l\mid b\) prescribe the same rational local square root of \(s\)
at every place over \(l\), to precision making \(z^2-s\) zero
modulo \(m\) there. Such roots exist by \eqref{eq:label153}.
At the other primes of \(m\) take \(z\equiv0\bmod m\).
Then \(z\) agrees modulo \(m\mathcal O_{H'}\) with an ordinary
integer, by the rational Chinese remainder theorem. In four
variables take \(w\) to be any integer multiple of \(m\)
sufficiently divisible at the possible denominator prime.
With either definition of \(h\), the coordinates
\[
                      x=h x_0,\qquad y=h y_0
\]
are integral and agree modulo \(m\) with ordinary integers.
This holds above \(b\) because both residues are zero,
and at the remaining prime powers of \(m\) by the common
rational local approximations. All the coordinates belong
to \(R\), and the norm identity gives \eqref{eq:any153}.

One can multiply \(\gamma\) by all powers of a positive
nontrivial Pell unit of norm one in \(\Z[\sqrt r]\) congruent
to one modulo \(m\). Such a unit is obtained by taking a
power in a finite residue group. The new pairs \(x,y\) are
still in \(R\) and are distinct since \(h\ne0\). For every
admissible choice of \(z\) and, where present, \(w\), they
are dense in the irreducible conic fibre. The choices of
\(z,w\) contain a product of infinite arithmetic progressions.
On \(h\ne0\) division by \(h\) identifies the family with a
product, proving density.
\end{proof}

\section[Uniformity and degree]{Two restrictions on the degree and the number of parameters}
\label{sec:bounds153}

We distinguish the use of one sequence on all subrings from
choosing a sequence for a specified subring. Throughout this
section \(W\) is computably enumerable and many-one complete,
and \(K\) is given by Theorem~\ref{th:hereditary153}.

\begin{theorem}\label{th:bounds153}
For each unital subring \(R\subseteq FK\) with fraction field
of infinite degree over \(\Q\), solubility of single integer
quadratic equations with three unknowns is undecidable.
However, no computable sequence of single equations of degree
at most two, even with varying arity, has index set equal to
\(W\) up to finitely many changes on \emph{every} decidable
subring of \(K\) with fraction field \(K\), including \(K\)
itself.
\end{theorem}

\begin{proof}
If \(R\) is a field use the first equation of
\eqref{eq:smooth153}. Otherwise some rational prime \(l\)
is a nonunit in \(R\), since every algebraic domain containing
\(\Q\) is a field. Use
\begin{equation}\label{eq:nonunit153}
      (1+lX)^2-r_iY^2-b_iZ^2=0.
\end{equation}
For all large negative instances the form in three homogeneous
coordinates is anisotropic over \(\Q_{p_i}\), by the valuation
argument above. Also \(1+lX\ne0\) in \(R\).

On a positive instance choose a late \(H_j\) in the fraction
field as above and \(m\ge1\) with \(\Z+m\mathcal O_{H_j}\subset R\).
The conic \(1-r_i u^2-b_i v^2=0\) has an \(H_j\)-point by
division by the first coordinate of the binary solution.
That coordinate cannot vanish because the field is totally real.
We need a rational integral local point at \(l\) to impose
the conductor condition. Choose an index cutoff past the
possible occurrence of \(l\) as \(p_i,q_i\) or \(r_i\).
At two take \(u=1/\sqrt{r_i},v=0\). At any other such prime
the nonsingular binary form represents one over the residue
field, and the point lifts. Use weak approximation on the
rational conic over \(H_j\) to take \(u,v\) arbitrarily close
to this same pair at every place above \(l\). In particular
they are integral there and congruent to common rational
integers modulo \(lm\) there. Choose a positive integer
\(c\equiv1\bmod l^{1+v_l(m)}\) clearing their other denominators
and divisible enough that \(cu,cv\) are multiples of \(m\)
at all places over primes dividing \(m\) other than \(l\).
The rational Chinese remainder theorem gives
\(cu,cv\in\Z+m\mathcal O_{H_j}\). Now put
\((X,Y,Z)=((c-1)/l,cu,cv)\). This proves the first assertion.
The vertex of this affine cone is excluded on the specified ring.

For the second assertion suppose a computable sequence \(G_i\)
works on \(K\). Put \(K_0=\Q\) and use the finite layers \(K_j\)
above. For each \(j\), solubility of \(G_i\) over \(K_j\)
is decidable by linear algebra and Hasse--Minkowski.
Thus infinitely many \(i\in W\) have points in \(K\) but
none in \(K_j\), since otherwise \(W\) would differ only
finitely from a decidable set. Choose an increasing sequence
of such \(i_j\) effectively by searching the enumeration of
\(W\) and points of \(K\) in parallel.

Every real embedding of \(K_j\) extends to one of the totally
real fields carrying the given point. Hence \(G_{i_j}\)
has no point at some finite place of \(K_j\).
For clarity, the local principle for affine quadratics
follows by diagonalizing the quadratic part. A nonzero
linear term on its radical gives a point. Otherwise complete
squares in the nondegenerate part. Zero target gives a point,
and for nonzero target isotropy of the homogenization
gives a point with last coordinate nonzero, either directly
or because an isotropic nondegenerate form represents every
scalar. Constant equations are immediate.

By compactness we can find a rational integer \(m_j\ge2\)
such that \(G_{i_j}\) has no zero modulo
\(m_j\mathcal O_{K_j}\), by searching finite quotients.
Put \(c_0=1,\ c_{j+1}=m_j c_j\) and
\[
               R_*=\sum_{j\ge0} c_j\mathcal O_{K_j}
\]
using finite sums. The summands are closed under products
into the summand of larger index, and the fraction field is
\(K\). Moreover
\[
       R_*\cap K_j=\sum_{k=0}^j c_k\mathcal O_{K_k}.
\]
Indeed the tail is in \(c_{j+1}\mathcal O_K\), whose intersection
with \(K_j\) is \(c_{j+1}\mathcal O_{K_j}\).
Membership is decidable by finding a layer after testing membership
in \(K\), then doing integer linear algebra there.
Every tuple from \(R_*\) reduces modulo \(m_j\mathcal O_K\) to a
tuple from \(\mathcal O_{K_j}\). Since
\(m_j\mathcal O_K\cap K_j=m_j\mathcal O_{K_j}\), this excludes
\(G_{i_j}\) for every \(j\). The infinitely many discrepancies
prove the assertion.
\end{proof}

\begin{proposition}\label{prop:tsen153}
Two integer coefficient parameters suffice for the binary
conics on all the fields \(L\) of Theorem~\ref{th:hereditary153},
up to the stated finite exceptions. A single integer parameter
entering polynomially into a generically smooth plane conic
with a fixed affine chart cannot do this, even if its values
are supplied by an arbitrary computable preprocessing of \(i\).
\end{proposition}
\begin{proof}
Use \(r_i,b_i\) for the upper bound. For the lower bound,
Tsen's theorem \cite{Tsen153} gives a point over
\(\overline{\Q}(t)\). A smooth conic with a point is rational,
so one can take an affine point. The coefficients of its two
rational functions belong to one number field \(F\).
For all but finitely many integer parameters it specializes
to an \(F\)-point. Thus over \(FK\) the parameter set is
cofinite and its inverse image by any computable map is
decidable, contrary to the required property.
\end{proof}

\section[Binary cubics on every subring]{Binary cubics on every subring of infinite degree}
\label{sec:cubic154}

Write \(\mathscr H_{m,d}(R)\) for the set of integer
polynomials of total degree at most \(d\) in at most \(m\)
variables that have a zero in \(R\). All rings here contain one
and are considered inside an effective algebraic closure of
\(\Q\). A truth-table reduction makes a finite computable list
of queries before receiving any answers, and then evaluates a
Boolean function of the answers.

\begin{theorem}\label{th:cubic154}
There exists a computable totally real algebraic field \(K\)
of infinite degree with the following properties.
For every number field \(F\), the compositum \(FK\) has
effective Northcott. For every subring \(R\subseteq FK\)
whose fraction field \(L\) has infinite degree over \(\Q\),
the halting problem is truth-table reducible to
\(\mathscr H_{2,3}(R)\) with at most three queries.
The queries use only smooth conics and geometrically integral
nodal cubics. The reduction may depend on \(R\).

If \(R\) has decidable membership, one query suffices.
For \(R\subseteq\mathcal O_{FK}\) one computable sequence
of nodal cubics works on all these rings, up to an effective
finite prefix depending only on \(F\). Every solution of
these cubics in the indicated rings is smooth. For \(F=\Q\)
there is no exceptional prefix.
\end{theorem}

The tower also satisfies Theorems~\ref{th:hereditary153}
and~\ref{th:bounds153}. The cubic test uses one fewer coordinate than the
uniform quartic test for arbitrary subrings.
In Theorem~\ref{th:threshold154} we exhibit a decidable ring
where the degree cannot be lowered further.

\subsection{What the node does}

Let \(p\) be a rational prime. In a number field a split
prime below will mean one split completely. For an algebraic
extension this means complete splitting in every finite
subextension. A nonunit prime of \(R\) is a rational prime
\(p\) such that \(1/p\notin R\).

\begin{lemma}\label{lem:node154}
Let \(b>1\) be odd and squarefree, \(r\in\Z_{>0}\) a nonsquare
unit modulo each prime of \(b\), and \(\delta\) a positive
rational prime not dividing \(b\). Consider
\begin{equation}\label{eq:node154}
             X^2=(\delta Y-1)^2(bY+r).
\end{equation}
This is a geometrically integral cubic with an ordinary
node at \((0,1/\delta)\).
\begin{enumerate}
\item If \(p\mid b\) splits completely in \(L\) and both
\(p,\delta\) are nonunits of \(R\), the cubic has no \(R\)-point.
\item If there is a number field \(H\subset L\) in which
every completion over each prime of \(b\) contains the
unramified quadratic extension of the corresponding rational
local field, the cubic has infinitely many smooth \(R\)-points.
\end{enumerate}
\end{lemma}
\begin{proof}
The linear factor \(bY+r\) is not a square in
\(\overline{\Q}(Y)\). The two tangent directions at the
node are distinct since \(b/\delta+r\ne0\). The point at
infinity is smooth, as is every other affine point by
differentiation. Away from the node put \(t=X/(\delta Y-1)\).
Then
\begin{equation}\label{eq:param154}
       t^2=bY+r,\qquad Y=(t^2-r)/b,\qquad X=(\delta Y-1)t .
\end{equation}

In (i) the node is unavailable. Take a maximal ideal of
\(R\) containing \(p\), and a valuation ring of \(L\)
dominating the corresponding local ring. Its restriction
to every number field inside \(L\) is a valuation ring above
\(p\), hence its residue field is \(\mathbb F_p\) by splitting.
The element \(t\) belongs to the valuation ring since
\(t^2=bY+r\) does. Reduction gives the impossible square
\(r\bmod p\).

In (ii) choose \(m\ge1\) such that
\(\Z+m\mathcal O_H\subseteq R\) by clearing the denominators
of an integral basis as in Section~\ref{sec:orders153}.
For each \(p\mid b\), \(r+b/\delta\) is a nonsquare unit
in \(\Q_p\). Its square root belongs to every completion
of \(H\) over \(p\). At that parameter the coordinates in
\eqref{eq:param154} are \(0,1/\delta\), both in \(\Z_p\).
At each prime of \(m\) away from \(b\) use \(t=0\), giving
\(0,-r/b\) in the corresponding rational local integers.
Choose an algebraic integer \(t\) close enough to these
parameters at every place over \(mb\), by the Chinese
remainder theorem. One may require precision
\(p^{1+v_p(m)}\) at \(p\mid b\), allowing for division by
\(b\). Thus \(X,Y\) are integral and agree modulo
\(m\mathcal O_H\) with ordinary integers. Infinitely many
choices of \(t\) remain after removing the two parameters
of the node. On the complement \(t\) is recovered from
the point.
\end{proof}

\begin{example}\label{ex:node154}
Take \(b=35,\ r=17,\ \delta=2\) and \(H=\Q(\sqrt{17})\).
The primes five and seven are inert in \(H\). In the order
\(\Z+35\mathcal O_H\), put \(t=204\sqrt{17}\).
Then \(Y=20213\) and \(2Y-1=40425\). More generally
it suffices to choose \(t=k\sqrt{17}\) with
\(34(k^2-1)\equiv35\bmod 35^2\). The node is unavailable
in the order. This calculation illustrates the local
construction independently of the choice of the tower.
\end{example}

\subsection{Prescribing completions in the tower}

\begin{lemma}\label{lem:local154}
In Proposition~\ref{prop:sim153} take \(m\) even.
In addition to the split places one may give a finite
disjoint list of odd primes \(p\ge5\) at which every
completion of \(H\) must be unramified quadratic over
\(\Q_p\). At each such prime assume that for every conic
on the list \(b_i+r_i y^2\) is a unit for some
\(y\in\Z_p\).
\end{lemma}
\begin{proof}
Choose \(c_i\) by the same simultaneous approximation,
requiring \(h_i(0)\) to be a unit at the new places.
Write \(V/\Q_p\) for the unramified quadratic extension
at one of them. Each \(h_i(0)\) has a square root in \(V\).
Use \(m/2\) distinct conjugate pairs in
\(\mathcal O_V\setminus\Z_p\) very close to zero as
the \(m\) roots of the local starting section in the proof
of Proposition~\ref{prop:sim153}. This section has coefficients
in \(\Z_p\). All \(d\) points are simple over \(V\) and
the nontrivial involution exchanges them in pairs.
Take disjoint small neighbourhoods respecting these pairs,
with each projected coordinate avoiding the closed subfield
\(\Q_p\). Simple points persist under sufficiently small
perturbations over \(\Z_p\). Avoid the discriminant locus
as before. This yields \(d\) distinct projected roots in
\(V\setminus\Q_p\), a condition open on the coefficients.
Impose these further congruences and keep the three auxiliary
primes of the proof away from the enlarged list.
The local conditions are effective. For example one can
check the ramification indices and residue degrees in the
resulting root field.
\end{proof}

Fix the diagonal halting set \(W\), indexed from one.
Use Section~\ref{sec:hereditary153} with three changes.
First take \(m_j=6j!\) in the specialization at stage \(j\)
and use the resulting \(d_j=m_j2^{|W_j|}\) in the height
bound. Second, at \(p_i,q_i\) with \(i\in W_j\) require
unramified quadratic completions by Lemma~\ref{lem:local154}.
At the primes of its own right hand side the conic has
\(r_i\) a unit, so that \(y=1\) works for the unit condition.
The other conics have unit constant term. The earlier
splitting conditions for unaccepted inputs are unchanged.

Third, we add auxiliary primes. Denote by \(\widetilde H_h\)
the normal closure of the factor at stage \(h\). A request
consists of an integer \(N\ge1\), a finite Galois extension
\(D/\Q\) in our fixed closure, and \(\sigma\in
\operatorname{Gal}(D/\Q)\). For every request and every
input \(a\ge1\) schedule one separate stage \(v\ge\max(N,a)\).
For instance enumerate pairs of requests and inputs and use
successive increasing stages meeting the lower bounds, leaving
any intermediate stages empty of requests.
Before constructing \(H_v\), form
\begin{equation}\label{eq:C154}
           C_{N,v}=M_N\prod_{N\le h<v}\widetilde H_h .
\end{equation}
If \(\sigma\) is trivial on \(D\cap C_{N,v}\), choose a fresh
prime \(P\) split in \(C_{N,v}\), with Frobenius \(\sigma\)
in \(D\) at a suitable prime above \(P\). Otherwise choose
a fresh prime split in \(C_{N,v}\) alone. Chebotarev gives
these choices since in the first case the two automorphisms
extend simultaneously to the compositum. Use \(P>v+3\),
avoid every already chosen label, including the current
primary labels, and reserve \(P\) against future use as a
label. All tests on the finite Galois data are effective.

For this \(P\), at every stage \(u\ge v\) require splitting
in \(H_u\) if \(a\notin W_u\), and unramified quadratic
completions if \(a\in W_u\). The conditions for splitting
are valid by the residue field calculation following
Proposition~\ref{prop:sim153}, and the constant terms are
units for the quadratic condition. Only finitely many
conditions occur at any stage. The construction is therefore
computable. Its use of the smaller field \(C_{N,v}\) in
place of \(M_v\) in the prime selection will be important.
The disjointness requirement on the new factor still uses
all of \(M_v\).

All arguments on subfields, heights and local obstructions
in Theorem~\ref{th:hereditary153} continue to apply.
In particular any \(L\) in Theorem~\ref{th:cubic154}
contains arbitrarily late individual factors. Fix \(F\)
and \(N\) with \(F\subseteq M_N^0\), taking \(N=1\)
when \(F=\Q\). On the auxiliary list for any fixed request
with this \(N\), a negative input \(a\) gives a prime split
in \(FK\), since all the factor fields before stage \(v\)
are contained in \(C_{N,v}\). A positive input gives the
required quadratic completions in every sufficiently late
factor. Thus for an auxiliary prime \(P\) which is a nonunit
of \(R\), the cubic of Lemma~\ref{lem:node154} with
\(b=P\) and any nonsquare unit \(r\bmod P\) detects \(a\in W\),
provided \(\delta\) is another nonunit prime.

\section[Prime denominators and subrings]{Choosing the denominator of a point on a conic}
\label{sec:ray154}

A difficulty with the preceding test is that the proposed
prime may be invertible in the ring. We show that a single
failure to put a known point on a conic into the ring
identifies a whole computable sequence of nonunit primes.

\begin{lemma}\label{lem:ray154}
In the tower of Section~\ref{sec:cubic154}, let \(N\) be
as there and let \(i\ge N\) belong to \(W\). Suppose that
both primes of \(b_i=p_iq_i\) are units of \(R\), but
\(x^2-r_i y^2=b_i\) has no \(R\)-point. There is a fixed
request \((N,D,\sigma)\) all but finitely many of whose
auxiliary primes are nonunits of \(R\).
\end{lemma}

\begin{proof}
Write \(r=r_i,\ b=b_i\). Choose \(H_j\subseteq L\) so
late that \(j>N,\ \sqrt r\in M_j^0\) and \(H_j\) contains
an integral solution of the conic. Put
\[
        T=M_N(\sqrt r)\prod_{N\le h<j}\widetilde H_h,
        \qquad A=H_j(\sqrt r).
\]
Here \(T\subseteq M_j\) is Galois over \(\Q\). Choose
\(H_k\subseteq L\), \(k>j\), with \([T:\Q]\mid d_k\),
possible because \(k!\mid d_k\). Write
\(H'=H_jH_k,\ A'=H'(\sqrt r)\). The symmetric factors are
disjoint from \(T\) and one another. In particular
\([A':A]=d_k\), and neither \(H_j\) nor \(H'\) contains
\(\sqrt r\). Denote the involution over \(H'\) by \(\iota\).

Choose \(m\) with \(\Z+m\mathcal O_{H'}\subseteq R\).
Since \(b\) is a unit of \(R\), we can remove from \(m\)
all powers of primes dividing \(b\). Let \(S\) be the
places of \(A\) above infinity and \(2mrb\).
The integral conic point gives \(\beta\in\mathcal O_A\)
of relative norm \(b\). At each rational prime \(l\mid 2mr\)
there is a local integral point \((x_l,y_l)\in\Z_l^2\)
by the local norm calculation in Section~\ref{sec:orders153}.
Choose \(u_0\in A^\times\) whose local values make
\(\beta u_0/\iota(u_0)\) as close as desired to
\(x_l+y_l\sqrt r\) above every such \(l\). Above \(b\)
take \(u_0\) close to one. These simultaneous approximations
use Hilbert's Theorem 90 in the local quadratic algebras
and weak approximation in \(A\), exactly as in that section.

Let \(J\) be the fractional ideal of \(u_0\) away from \(S\).
On \(A'\) take a ray modulus supported at all places over \(S\)
with large finite exponents and all real places. Choose the
exponents and the preceding approximations so that replacing
\(u_0\) by \(u_0 v_0\), with \(v_0\) congruent to one at this
modulus, makes the coefficients of
\(\beta u_0 v_0/\iota(u_0v_0)\) in the basis \(1,\sqrt r\)
integral above \(2mrb\), and congruent to \(x_l,y_l\)
modulo \(m\) above \(l\mid m\). This is possible by continuity,
including at the places over \(2r\).
Let \(U/A'\) be the ray class field and \(\tau\) the Artin
element of \(J\mathcal O_{A'}\), using arithmetic Frobenius.

\paragraph{Compatibility with complete splitting.}
For \(v>k\) let \(B_v=C_{N,v}(\sqrt r)\) and put
\(G=\operatorname{Gal}(B_v/A)\) and
\(G'=\operatorname{Gal}(B_v/A')\). We claim that
\[
                  \tau|_{U\cap B_v}=1 .
\]
Indeed
\[
       G=\operatorname{Gal}(T/\Q(\sqrt r))
          \times S_{d_j-1}\times\prod_{j<h<v}S_{d_h},
\]
and \(G'\) replaces just \(S_{d_k}\) by \(S_{d_k-1}\).
Inclusion induces an isomorphism on abelianizations since
both symmetric groups have the sign as abelianization.
In particular \(G'\cap[G,G]=[G',G']\). If \(B_v^0/A\)
is the maximal abelian subextension, then
\(A'B_v^0\) is the maximal abelian subextension over \(A'\)
inside \(B_v\), and contains \(U\cap B_v\).
The exponent of \(\operatorname{Gal}(B_v^0/A)\) divides
\(d_k\), since \(d_k\) is even and divisible by \([T:\Q]\).

Consider the idèle \(z\) of \(A\) equal to \(u_0\) off \(S\)
and one on \(S\). Its extension to \(A'\) has Artin element
\(\tau\) on \(U\). Its norm down to \(A\) is \(z^{d_k}\).
Norm compatibility of global reciprocity \cite{CFT153}
shows that the Artin element of the extended idèle acts
trivially on \(B_v^0\), hence on \(A'B_v^0\). This proves
the claim without assuming that the growing list of symmetric
extensions is unramified outside \(S\).

\paragraph{One fixed request.}
Let \(D\) be the normal closure of \(U\) over \(\Q\).
The fields \(D\cap B_v\) stabilize since they increase
inside the finite extension \(D\). For any \(v\) after
stabilization, \(\tau\) on \(U\) and the identity on \(B_v\)
agree on their intersection. Both fields are Galois over
\(A'\). Extend this pair to an automorphism of the algebraic
closure and let \(\sigma\) be its restriction to \(D\).
Then \(\sigma\) is trivial on \(D\cap C_{N,w}\) for
every sufficiently large \(w\). Thus this one request
works for every sufficiently large input \(a\), independently
of the enumeration time of \(a\).

For its prime \(P\) avoid the finite set below \(S\) by
taking \(a\) large. There is a prime of \(D\) over \(P\)
with Frobenius \(\sigma\). Its restriction \(\mathfrak P\)
to \(A'\) has absolute degree one, since \(\sigma\) fixes
\(A'\) pointwise. Its Artin element on \(U\) is \(\tau\).
Consequently
\[
          \mathfrak P(J\mathcal O_{A'})^{-1}=(v_0)
\]
with \(v_0\) congruent to one at the ray modulus and positive
at the real places. The element \(u=u_0v_0\) has ideal
\(\mathfrak P\) away from the specified places.

Write \(\beta u/\iota(u)=x+y\sqrt r\).
This has norm \(b\). Away from \(S\) the two coordinates
can have denominators only above \(P\), by the unit
discriminant of the basis there. They are integral over the
finite places in \(S\), with the required rational residues
at \(m\). Thus for a large \(h\),
\(P^h x,P^h y\in\Z+m\mathcal O_{H'}\), by the rational
Chinese remainder theorem. If \(P\) were invertible in \(R\)
this would give the excluded \(R\)-point. Every sufficiently
late prime in the request is therefore a nonunit.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:cubic154}]
If \(R\) is a field use the primary binary conics.
Otherwise \(R\) has a nonunit rational prime \(\delta\),
since an algebraic domain containing \(\Q\) is a field.
Ignore a finite prefix so that \(i\ge N\) and \(\delta\nmid b_i\).
In every reduction below one can pad halting instances
beyond the prefix. Namely, produce an equivalent program
ignoring its own argument and append unused instructions
until its index exceeds the bound.

If the hypotheses of Lemma~\ref{lem:ray154} hold for even
one input, use its fixed request. On all sufficiently large
inputs \(a\) the selected \(P\) is a nonunit distinct from
\(\delta\). Find a positive nonsquare residue \(r_P\) modulo
\(P\) by finite search. Equation~\eqref{eq:node154} with
\(b=P,r=r_P\) now detects \(a\in W\).

In the remaining case use the answers to the following
three queries, in order \(U_i,C_i,D_i\):
\[
  b_i(X-Y^2)=1,\qquad
  X^2-r_iY^2=b_i,\qquad
  X^2=(\delta Y-1)^2(b_iY+r_i).
\]
The first detects invertibility of \(b_i\). If true, use
\(C_i\). The reverse implication follows over \(L\) from the
primary splitting obstruction, and the forward implication
is precisely the absence of the failure in Lemma~\ref{lem:ray154}.
If false, use \(D_i\). On negative instances at least one
prime of \(b_i\) is a nonunit split in \(L\). On positive
instances a sufficiently late factor contained in \(L\)
has the required completions at both primes. Apply
Lemma~\ref{lem:node154}. Thus \((U_i\land C_i)\lor
(\neg U_i\land D_i)\) gives the answer. For a decidable
ring, test \(1/b_i\in R\) directly, leaving just one query.

When \(R\subseteq\mathcal O_{FK}\), all primes are nonunits
and one can always take \(\delta=2\) in \(D_i\). This is
the same list on all these rings, with every \(R\)-point
off the node. For \(F=\Q\) no padding is needed.
\end{proof}

The request selected in the first case need not be found
from a presentation of the ring. The argument proves the
existence of a finite request and a finite threshold, which
can be built into the reduction for that ring. The equations
are given by computable coefficient lists. The proof places
no polynomial bound on the sizes of the coefficients.

\begin{corollary}\label{cor:extra154}
The uniform list for integral subrings also works in the
following two forms, each of total degree three with all
variables essential:
\[
 X^2+b_i Z^2=(2Y-1)^2(b_iY+r_i),\qquad
 X^2+b_i(Z^2-r_i W^2)=(2Y-1)^2(b_iY+r_i).
\]
All integral points are smooth. In each affirmative case
the projection to \(Y\) assumes infinitely many values.
\end{corollary}
\begin{proof}
Set the extra variables equal to zero for existence.
On a negative instance use a valuation over \(p_i\) as
in Lemma~\ref{lem:node154}. Its value group is \(\Z\)
after normalization and its residue field is \(\mathbb F_{p_i}\).
Divide by \((2Y-1)^2\). The nonzero values of the binary form
\(Z^2-r_i W^2\) have even valuation, as do the squares.
Thus the two nonzero terms on the left have different
valuation parity. Their sum must be a unit. The square term
must then be a unit, and reduction would make \(r_i\) a
square. The same argument covers vanishing terms.
Differentiation shows that the only singular point is the
excluded vertex \(Y=1/2\) with all other coordinates zero,
and that the first partial derivatives are independent
over the constants.
\end{proof}

\section[An exact threshold]{A ring with an exact threshold in degree and arity}
\label{sec:threshold154}

The ring will be chosen inside the algebraic integers of
\(K\). We make the status of each binary quadratic equation
permanent at a computable finite stage. The only infinite
families requiring a descent argument are conics with two
points at infinity. We use Chevalley's congruence theorem
for units \cite[Theorem~1]{Chev154}, which says that any
finite-index subgroup of the units of a number field
contains all units congruent to one modulo some nonzero ideal.

\begin{lemma}\label{lem:order154}
Let \(F\subseteq E\) be number fields and \(B\) an order in
\(F\), meaning a unital subring of \(\mathcal O_F\) of finite
additive index. Let \(f\in\Z[X,Y]\) have degree at most two.
Then
\[
 f(B^2)\ni0\quad\Longleftrightarrow\quad
 0\in f\big((B+m\mathcal O_E)^2\big)
                  \quad\text{for every positive integer }m .
\]
Existence over each of the displayed orders is decidable.
In particular, when the left side fails, one can effectively
find an \(m\) at which the right side fails.
\end{lemma}

\begin{proof}
Only descent from right to left needs proof. Take solutions
\((x_n,y_n)\) with \(m=n!\). We will use the following
observation in any fixed finite extension \(M\) of \(E\).
If \(z\in M\) satisfies \(z\in B+n!\mathcal O_M\) for
arbitrarily large \(n\), then \(z\in B\). Indeed it is
integral, and the images of \(n!\mathcal O_M\) in the
finitely generated abelian group \(\mathcal O_M/B\)
have trivial intersection. The same conclusion holds
with \(n!\mathcal O_M\) replaced by \((n!/c)\mathcal O_M\)
for a fixed positive integer \(c\).

\paragraph{Lines and parabolas.}
A linear equation is an integer linear system on an additive
basis of the order. Descent follows directly by the observation
applied to the image of this linear system, using a fixed
denominator if necessary. For a geometrically reducible
quadratic choose a line containing infinitely many of the
points and a finite Galois extension \(M/F\) containing
\(E\) and both lines. If the line is defined over \(F\),
the same linear argument applies, with its image lattice
inside a fixed fractional ideal. Otherwise compare with a
distinct conjugate over \(F\). At the chosen points the
equation of the conjugate line holds modulo \(n!\mathcal O_M\)
after clearing denominators, since the points are congruent
to \(B^2\). For parallel lines this would force a nonzero
constant to be divisible by arbitrarily large factorials.
For intersecting lines, linear elimination forces each
coordinate to approach the corresponding coordinate of
the intersection modulo \((n!/c)\mathcal O_M\) for a fixed
\(c\). The observation gives an intersection in \(B^2\).
For deciding existence over one order one may simply solve
the line equations by integer linear algebra in \(M\).

For a geometrically irreducible parabola a unimodular
integer linear change of coordinates puts the equation in
the form \(dY=g(X)\), with \(0\ne d\in\Z\) and
\(g\in\Z[X]\). Indeed the quadratic part is a rational
multiple of the square of a primitive linear form.
Over an order it suffices to test the finite quotient by
\(d\). For descent choose \(n!\) divisible by \(|d|\)
times an integer \(c\) with \(c\mathcal O_F\subseteq B\).
Replace \(x_n\) by its representative \(x\in B\) modulo
\(n!\mathcal O_E\). Then \(g(x)/d\) differs from the
representative of \(y_n\) by an element of
\(c\mathcal O_E\cap F\subseteq B\).

\paragraph{Two points at infinity.}
For the remaining conic, a rational translation to the centre
and a rational linear change give, after fixed clearings,
\begin{equation}\label{eq:units154}
            U V=c,\qquad U=P+\sqrt d\,Q,\quad V=P-\sqrt d\,Q,
\end{equation}
where \(d,c\) are nonzero integers, and \(P,Q\) are
independent integral affine linear forms in \(X,Y\).
Here \(d\) may be a square. Use a finite Galois extension
\(M/F\) containing \(E\) and \(\sqrt d\). Every solution in
\(\mathcal O_E\) gives algebraic integers \(U,V\) dividing
\(c\). Up to passage to a subsequence the ideal of \(U\)
is fixed. Choose generators \(u_0,v_0\) with \(u_0v_0=c\).
Then \(U=u_0\epsilon,\ V=v_0\epsilon^{-1}\) with
\(\epsilon\in G=\mathcal O_M^\times\).

For \(\sigma\in\operatorname{Gal}(M/F)\) put
\(s_\sigma=\sigma(\sqrt d)/\sqrt d\in\{1,-1\}\).
The two recovered coordinates belong to \(F\) precisely when
\begin{equation}\label{eq:descunits154}
 \psi_\sigma(\epsilon):=\sigma(\epsilon)\epsilon^{-s_\sigma}
 =a_\sigma,\qquad
 a_\sigma=
 \begin{cases}
 u_0/\sigma(u_0)&s_\sigma=1,\\
 v_0/\sigma(u_0)&s_\sigma=-1 .
 \end{cases}
\end{equation}
Indeed the required condition is \(\sigma U=U\) or
\(\sigma U=V\), respectively, and \(UV=c\) gives the
companion equality. For the solutions under consideration,
the same identities for \(U,V\) hold modulo \(n!\mathcal O_M\)
because their coordinates are congruent to elements of \(B\).
Thus the \(a_\sigma\) are units. At each finite place the two
sides before division have fixed valuations and arbitrarily
high congruence, so their valuations agree. Moreover
\(\psi_\sigma(\epsilon_n)\) tends to \(a_\sigma\) in every
finite congruence quotient of \(G\).

Fix a positive integer \(q\) large in divisibility, so that
congruence of units modulo \(q\mathcal O_M\) gives congruence
of the recovered coordinates modulo \(c_0\mathcal O_M\),
where \(c_0\mathcal O_F\subseteq B\). It suffices to multiply
\(c_0\) by a denominator clearing the entire inverse affine map,
including the division by \(2\sqrt d\) in \eqref{eq:units154}. Pass to one residue class of the units
modulo \(q\), say \(\epsilon_*G(q)\). The image of this coset
under \(\psi=(\psi_\sigma)_\sigma\) is a coset of a subgroup
of the finitely generated abelian group \(G^{[M:F]}\).
Every such coset is closed in the profinite topology,
since the quotient by the subgroup is residually finite.
Chevalley's theorem identifies this topology with the
congruence topology, also on the finite product. Indeed
any finite-index subgroup contains a fixed power of the
whole product, and one can apply the theorem in each
coordinate and take a common modulus.
Thus \((a_\sigma)_\sigma\) belongs to that image.
Choose a unit in the coset giving these exact equalities.
Its recovered coordinates are in \(F\) and congruent to
elements of \(B\) modulo \(c_0\mathcal O_M\). They belong
to \(B\), proving descent.

For the decision over a single order \(B\), take \(E=F\).
Factor \((c)\), test principality of the finitely many
divisors and compute generators, a basis of the free part
of \(G\) and its torsion subgroup by standard number field
algorithms \cite{Cohen154}. For each divisor with generator
\(u_0\) take \(v_0=c/u_0\). Discard nonunit targets in
\eqref{eq:descunits154} and solve the resulting linear
equations in unit exponents, including torsion congruences.
One can find exponent coordinates of known units by
enumeration. For each nonempty coset of solutions test
finitely many representatives modulo \(q\) as above,
using the finite orders of its generating units in the
residue group. Once the recovered coordinates lie in \(F\),
membership in \(B^2\) is constant on each such class.
This gives the decision procedure. It uses no effective
bound in Chevalley's theorem. Search over \(m\) now gives
the last assertion of the lemma.
\end{proof}

\begin{theorem}\label{th:threshold154}
There is a decidable unital subring \(R_*\subseteq\mathcal O_K\)
with fraction field \(K\) from Theorem~\ref{th:cubic154}
such that, for \(m,d\ge1\), the problem
\(\mathscr H_{m,d}(R_*)\) is decidable exactly when
\[
                m=1,\qquad d=1,\qquad
                   \text{or}\qquad (m,d)=(2,2)
\]
where the alternatives are inclusive. In all remaining cases
it is many-one complete among computably enumerable sets.
The decision procedures in the first two cases are uniform
in the unrestricted parameter.
\end{theorem}
\begin{proof}
Use the computable finite layers \(K_j\) of \(K\).
Enumerate the integer polynomials \(f_1,f_2,\ldots\)
of degree at most two in two variables. Start with
\(B_0=\Z\subset K_0=\Q\). Having constructed \(B_j\),
decide the first \(j+1\) questions over this order.
For every negative answer use Lemma~\ref{lem:order154}
to choose an integer preserving the negative answer on
passing to the next layer. Take \(m_j\) a common multiple
of these integers and of a conductor integer for \(B_j\).
Put
\[
              B_{j+1}=B_j+m_j\mathcal O_{K_{j+1}},
                  \qquad R_*=\bigcup_{j\ge0}B_j .
\]
These are orders and \(B_{j+1}\cap K_j=B_j\) because
\(m_j\mathcal O_{K_j}\subseteq B_j\). Enlarging the
chosen positive integer by divisibility only shrinks the
new order. Thus each answer about \(f_i\) is fixed from
stage \(i-1\) on. Every tuple lies in some stage, proving
decidability of the binary quadratic problem.

The intersection equalities show that membership in \(R_*\)
is decidable. First decide membership in \(K\), then find
a containing layer and test the corresponding order by
integer linear algebra. Every layer lies in the fraction
field since its order contains a nonzero integer multiple
of the full ring of integers. A univariate zero can be
tested by listing algebraic roots and deciding membership.
For an integer linear equation the coefficients generate
the ideal of their rational integer gcd, by B\'ezout.
Membership of the right hand side in this ideal is decidable
by testing its quotient by that gcd. The zero gcd case
is immediate.

Theorem~\ref{th:cubic154} gives many-one completeness at
\((2,3)\), with \(\delta=2\). The proof of
Theorem~\ref{th:bounds153} gives it at \((3,2)\), using
the nonunit two in \eqref{eq:nonunit153}. In each case
the negative and positive instances are separated by a
computable list after at most a finite prefix, and the
upper bound follows by enumeration. These two cases
cover the remaining pairs.
\end{proof}

The order construction works in any computable tower of
number fields with decidable union. Its use here relies
on the cubic conclusion for \emph{every} subring inside
the algebraic integers of the tower. The ring \(R_*\)
has infinite degree over \(\Q\) in its fraction field.
The theorem gives no reduction to a fixed finite layer
or to ordinary integers.

\section[The ranks three and four]{Which quadratic equations cause undecidability?}
\label{sec:quadric154}

The sharp boundary can be located more precisely in ranks
three and four. Here the rank of a quadratic polynomial
means the rank of its homogeneous quadratic part over \(\Q\).

\begin{theorem}\label{th:quadric154}
One can choose the same ring \(R_*\) in
Theorem~\ref{th:threshold154} so that the existence of a zero
is uniformly decidable for all integer quadratic equations
of arbitrary arity outside the following class:
after removing unused linear directions the equation is
\[
                     q(x-v)=0,
\]
where \(q\) is nondegenerate, indefinite over \(\mathbb R\),
of rank three or four, and the rational vertex \(v\)
does not belong to \(R_*^{\operatorname{rank}q}\).
In particular every geometrically smooth affine quadric
is covered by the algorithm.

Within the exceptional class the problem is many-one
complete in each of ranks three and four separately,
even with exactly that many variables and fixed vertex
\((-1/2,0,\ldots,0)\). Every \(R_*\)-point of these examples
is smooth.
\end{theorem}

We use integral strong approximation as formulated in
Colliot-Th\'el\`ene and Xu~\cite[Theorems~6.1 and 6.3]{CTX154}.
For an order \(B\) of a number field \(F\) put
\(B_p=B\otimes_{\Z}\Z_p\), viewed as a full lattice in
\(\prod_{w\mid p}F_w\). The use of this lattice retains
the congruences between different places above the same
rational prime.

\begin{lemma}\label{lem:even154}
Let \(F\subset E\) be totally real number fields with
\([E:F]\) even. Let \(q\) be a nondegenerate indefinite
rational form of rank \(n\ge3\), \(v\in\Q^n\), and
\(c\in\Q^\times\). Suppose that \(q(x-v)=c\) has a
solution in \(B_p^n\) at each finite prime \(p\).
Then it has a solution in \((B+m\mathcal O_E)^n\) for
every integer \(m\ge1\).
\end{lemma}
\begin{proof}
Choose \(D\ge1\) so that \(Dv\) is integral. After setting
\(y=D(x-v)\) and multiplying the equation by a fixed
positive integer, we have the homogeneous representation
problem \(Q(y)=a\) with \(Q\) integral and \(a\) a nonzero
integer. The given local points supply integral local points
over \(F\), and indefiniteness supplies real ones. Choose a
rational point over \(F\) by Hasse--Minkowski, applied to
\(Q\perp\langle-a\rangle\). A homogeneous zero with last
entry zero causes no difficulty since an isotropic
nondegenerate form represents every scalar.

Extend the local points to all places of \(E\) above the
chosen places of \(F\). For \(n\ge4\) apply
\cite[Theorem~6.1]{CTX154} to \(Q\) representing
\(\langle a\rangle\), with a real place omitted.
For \(n=3\) use \cite[Theorem~6.3(iii)]{CTX154}.
We check the condition in that theorem. Use the same
\(F\)-point as base point over both fields. The local
torsor classes for the stabilizer torus then restrict under
extension of local fields. In the notation of that theorem
the classes are represented by scalars modulo norms for
one quadratic algebra, and the local Artin symbols take
values in \(\Z/2\). In the split case they vanish. Otherwise
restriction of a scalar from \(F_w\) to \(E_u\) multiplies
its symbol by \([E_u:F_w]\), by norm compatibility since
the norm of the scalar is its power of that degree.
Thus the sum above each \(w\) is \([E:F]\) times the
original symbol, hence zero. This also applies at infinity.
The required approximation is therefore available in rank
three as well.

In both cases there is a global point integral at every
finite place of \(E\) and as close as desired to the given
points above primes of \(Dm\). At these primes require
agreement for \(y\) modulo \(Dm\mathcal O_{E_u}\), so that
\(x\) is integral and agrees with the chosen tuple modulo
\(m\). At the remaining finite places \(D\) is a unit.
For \(p\mid m\) each prescribed tuple came from \(B_p^n\).
The Chinese remainder theorem on the lattice \(B\)
gives one tuple in \(B^n\) representing all the residues.
This proves the assertion.
\end{proof}

\begin{lemma}\label{lem:cone154}
In the same setting take \(c=0\) and suppose \(q\) is
isotropic over \(E\). The conclusion holds without the
parity assumption on \([E:F]\), with a solution different
from \(v\).
\end{lemma}
\begin{proof}
Choose \(D\) with \(Dv\in\Z^n\) as before. At the places
above \(Dm\), approximate the given translated vectors
\(x-v\) by nonzero local zeros of \(q\). At zero one can
do this by scaling a nonzero isotropic vector. The punctured
cone satisfies weak approximation over \(E\). Indeed, after
splitting off a hyperbolic plane, write \(q=st+q_0(z)\)
and use \(s,z\) as coordinates on \(s\ne0\). This open
set is locally dense at every smooth point. Take a nonzero
global zero \(y\) so close that \(v+y\) is integral there
and agrees with the prescribed points modulo \(m\).
Now choose an ordinary positive integer \(h\equiv1\bmod Dm\)
clearing the denominators of \(y\) away from \(Dm\).
Since \(Dy\) is integral at the specified places,
\(v+hy\) preserves the same congruences. This gives the
claimed point by the lattice argument above.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:quadric154}]
Strengthen the construction of \(B_j\) in
Theorem~\ref{th:threshold154}. Require \(m_j\mid m_{j+1}\).
At step \(j\) also consider the first \(j+1\) members of an
effective list of all integer quadratic polynomials of
arbitrary arity. We describe finite extra divisibility
requirements on \(m_j\). The arguments for binary quadratics,
decidability of membership and the fraction field are unchanged.

A unimodular change of variables puts the radical of the
quadratic part in the last coordinates. This is possible
because its intersection with the integer lattice is
saturated. If a linear term remains on the radical, write
the equation as \(g(x)+dY=0\), \(d\ne0\), by another
unimodular change. Solubility over \(B_j\) is a finite test
modulo \(dB_j\). Require \(|d|c_j\mid m_j\) for a conductor
integer \(c_j\mathcal O_{K_j}\subseteq B_j\).
Every later tuple is congruent to a tuple in \(B_j\)
modulo \(m_j\mathcal O_K\). Reducing the whole equation
and intersecting with \(\mathcal O_{K_j}\) shows that a
later solution already gives \(g(x)\in dB_j\) for some
\(x\) over \(B_j\). Hence this decision is final.

Otherwise delete the unused coordinates. Ranks at most
two have been handled. Complete squares in the remaining
equation to obtain \(q(x-v)=c\), with rational \(v,c\).
For a definite form, at each real embedding the coordinates
of a solution lie in an effectively bounded box. Both
\(K_j\) and \(K_{j+1}\) are totally real. All integral
solutions in either layer can thus be listed by lattice
enumeration, or by the bounds on coefficients of minimal
polynomials. If none lies in \(B_j^n\), some multiple of
the conductor excludes every solution from
\((B_j+m_j\mathcal O_{K_{j+1}})^n\). This follows for the
finite list by the observation at the start of
Lemma~\ref{lem:order154}, and one finds a multiple by search.
Repeat this rule at every later step.

For indefinite \(q\) of rank at least three, decide the
existence of solutions over every \((B_j)_p\). Outside the
finite set of primes dividing twice the determinant, the
conductor, or a denominator of the completed equation,
a nondegenerate form of rank at least three over each
residue field represents every scalar at a nonzero vector.
This follows by splitting off a hyperbolic plane. The
solutions lift, and the order is maximal there. Within
the finite set, if \(c=0\) and \(v\in\Z_p^n\) use the
vertex. Otherwise all local solutions are smooth in every
factor. Indeed for \(c=0\) a rational coordinate of \(v\)
with negative valuation stays nonintegral at every place
over \(p\). Use a parallel search for a solution and an
obstruction. For the first search approximate tuples in
the open lattice \((B_j)_p^n\) by elements of \(B_j^n\).
At each place above \(p\) look for an approximation satisfying
the one-variable Hensel inequality in some coordinate,
to precision keeping the correction inside the given open
lattice. The coordinates used may differ by place.
A smooth solution guarantees success by density and continuity
of the nonzero partial derivatives. For the second search,
if a prime fails, compactness
gives a failed test for the original integer polynomial
modulo \(p^a B_j\), found by search over \(a\). Require
\(p^a c_j\mid m_j\). As before no future solution can then
occur, since
\[
        m_j\mathcal O_K\cap K_j
        =m_j\mathcal O_{K_j}\subseteq p^a B_j .
\]

Suppose all local tests pass. If \(c\ne0\), apply
Lemma~\ref{lem:even154} with \(E=K_{j+1}\), whose degree
over \(K_j\) is even. Whatever the other requirements
on \(m_j\), a solution belongs to the next order.
If \(c=0\) and \(v\) belongs to \(R_*^n\), it gives a
solution. This condition just means \(v\in\Z^n\).
Otherwise solubility after the local tests is equivalent
to isotropy of \(q\) over \(K\). Indeed any solution proves
isotropy. Conversely an isotropic vector occurs in some
finite layer \(E=K_h\), \(h>j\). The order \(B_h\)
contains \(B_j+m\mathcal O_{K_h}\) for some \(m\), so
Lemma~\ref{lem:cone154} applies. In rank at least five
indefiniteness implies isotropy already over \(\Q\),
by the local dimension bound and Hasse--Minkowski.
No isotropy query over \(K\) is made in constructing the ring.

Finally use the two families
\[
 \begin{aligned}
 (1+2X)^2-r_iY^2&=b_i Z^2,\\
 (1+2X)^2-r_iY^2&=b_i(Z^2-r_iW^2).
 \end{aligned}
\]
On a positive instance Theorem~\ref{th:bounds153} and its
proof with the nonunit two give the first solution, and
\(W=0\) gives the second. On a negative instance the two
nonzero sides would have opposite valuation parity at
\(p_i\). Vanishing of both sides would force the excluded
vertex, since \(r_i\) is a nonsquare there. Each quadratic
part is nondegenerate of the indicated rank. The only
geometric singularity is the vertex. This proves the two
completeness assertions and finishes the proof.
\end{proof}
\section[One prime in three equations]{One prime in three equations over algebraic integers}
\label{sec:prime155}

We can fix the tangent lines of the nodal cubic and the
binary form on each side of the quaternary equation. We use
the same prime, to the first power, in all three tests.

\begin{theorem}\label{th:prime155}
The field \(K\) in Theorem~\ref{th:cubic154} can be chosen
with a computable sequence of distinct primes \(p_i'\equiv
-1\bmod 40\) having the following property. Let \(F\) be
any number field with a real embedding. Let \(R\) be any
unital subring of \(\mathcal O_{FK}\) whose fraction field
has infinite degree over \(\Q\). For \(p=p_i'\), each of
\begin{equation}\label{eq:three155}
\begin{aligned}
 C_p:\quad X^2+(5Y-1)^2&=p(5Y-1)^3,\\
 T_p:\quad (1+5X)^2+Y^2&=pZ^2,\\
 U_p:\quad (1+5X)^2+Y^2&=p(Z^2+W^2)
\end{aligned}
\end{equation}
has a point over \(R\) if and only if \(i\) belongs to the
diagonal halting set, for all \(i\) beyond an effective
bound depending only on \(F\). For \(F=\Q\) this holds
for every \(i\). All \(R\)-points are smooth. Affirmative
inputs have infinitely many such points.
\end{theorem}

\begin{proof}
In the choice of the primary primes \(p_j,q_j\) in
Section~\ref{sec:hereditary153} require splitting also
in \(\Q(\zeta_8)\), without enlarging \(M_j\) itself.
Keep the auxiliary factorization primes away from two. Thus every primary \(b_j\equiv1\bmod8\).
Make every factor \(H_j\) have unramified quadratic
completions at two. To do this, take all the shifts \(c_i\)
in Proposition~\ref{prop:sim153} divisible by four. Each
\(h_i(0)\) is then a nonzero square in \(\Q_2\).
Over the unramified quadratic extension \(V/\Q_2\) use
the \(m/2\) conjugate pairs in the proof of
Lemma~\ref{lem:local154}. Choose the pairs close enough to
zero that all \(h_i\) still take nonzero square values in
\(V\). The local points are simple in characteristic zero.
Their projections remain outside \(\Q_2\) under small
perturbations. As before a perturbation over \(\Z_2\)
separates all projections, since the discriminant polynomial
is nonzero. No assertion about simple reduction modulo two
is needed. All other local choices in that lemma are at odd
primes.

Fix a complex conjugation in our effective algebraic
closure, using the model by complex algebraic numbers.
Use the auxiliary request of Section~\ref{sec:cubic154}
with input \(i\),
\[
       N=1,\qquad D=M_i^0\Q(\zeta_{40}),\qquad
       \sigma=\text{complex conjugation on }D .
\]
The field \(C_{1,v}\) in \eqref{eq:C154} is totally real,
since \(M_1^0=\Q\) and the normal closures of the factors
are totally real. The compatibility test always succeeds.
Write \(p_i'\) for the resulting auxiliary prime.
Its Frobenius on the cyclotomic subfield gives the stated
congruence. All these requests are effective.

Choose a real copy \(F'\) of \(F\). Once \(M_i^0\) contains
the normal closure of \(F\), the chosen Frobenius fixes
\(F'\) pointwise. At the selected prime this gives an
embedding of \(F'\) into \(\Q_p\), since \(p\) is unramified
and the decomposition group is generated by Frobenius.
Thus \(F\) has a completion equal to \(\Q_p\).
On a negative input \(p\) splits completely in \(K\).
Extend the chosen embedding of \(F\) to \(FK\) inside an
algebraic closure of \(\Q_p\). Every element of \(K\)
then maps into \(\Q_p\), and \(R\) maps into \(\Z_p\).
Only one such embedding is required.

The point \(X=0,\ Y=1/5\) of \(C_p\) is excluded by
integrality over \(\Z\). Elsewhere \(t=X/(5Y-1)\) gives
\begin{equation}\label{eq:par155}
 t^2+1=p(5Y-1),\qquad Y=\frac{t^2+1+p}{5p},\qquad
 X=(5Y-1)t .
\end{equation}
At the chosen embedding \(t\) is integral, which would
give a square root of \(-1\) modulo \(p\). For the two
cones every nonzero sum of two squares in \(\Q_p\) has
even valuation since \(p\equiv3\bmod4\). Thus both sides
must vanish, forcing the vertex with \(X=-1/5\).
This too is excluded. The exclusions concern \(R\), even
though the singular points themselves are \(p\)-integral.

On an affirmative input the fraction field contains an
arbitrarily late factor \(H\) with unramified quadratic
completions over both \(p\) and two. Choose \(m\) with
\(\Z+m\mathcal O_H\subseteq R\). For \eqref{eq:par155}
at \(p\) use \(t=\sqrt{-1}\) in each of these completions.
At every other finite prime use \(t=0\), giving the
rational coordinates \(0,(1+p)/(5p)\), integral there
because \(5\mid 1+p\). Approximate at all places over
\(5pm\) by an algebraic integer of \(H\) modulo
\(5pm\mathcal O_H\), interpreted locally. The Chinese
remainder theorem gives both coordinates in
\(\Z+m\mathcal O_H\) and infinitely many choices of \(t\).

For \(T_p\) the form \(u^2+y^2-pz^2\) is isotropic over
\(H\). At \(p\) use \(\sqrt{-1}\). At two the unramified
quadratic extension contains a primitive cube root \(\omega\)
of unity. Then \(\omega^2+(\omega^2)^2=-1\), and
\(-p\) is a square in \(\Q_2\) since \(p\equiv7\bmod8\).
The remaining finite places have odd residue characteristic
and unit determinant, so a nonzero zero over the residue
field lifts. At real places use positivity of \(p\).
Hasse--Minkowski proves the assertion.

For the congruences defining the order, \(T_p\) has a
rational local integral point at every prime. Away from
five use its vertex, and at five use \(X=Z=0\),
\(Y=\sqrt{-1}\). Lemma~\ref{lem:cone154} with base \(\Q\),
order \(\Z\) and extension \(H\) gives a nonvertex point
over \(\Z+m\mathcal O_H\). Scaling about the vertex by
integers congruent to one modulo \(5m\) gives infinitely
many. Put \(W=0\) for \(U_p\). The gradients show that
the only singularities are the excluded node and vertices.
\end{proof}

The use of five allows the local point at two to be the
vertex. With \(1+2X\) in place of \(1+5X\) the two sides
of \(U_p\) have disjoint sets of possible residues modulo
eight over \(\Z\), and hence over \(\Z+8\mathcal O_K\).
The real embedding hypothesis also matters. Over
\(\mathcal O_{K(\sqrt{-1})}\) one can always
choose an integral \(t\) congruent to \(\sqrt{-1}\)
modulo \(p\) and to zero modulo five. This gives an
integral point for every prime on the list.

The lists in \eqref{eq:three155} are uniform in \(R\).
On a decidable such ring the three existence problems,
even restricted to primes \(p\equiv-1\bmod40\), are
many-one complete among computably enumerable sets.
A finite exceptional prefix may be avoided by padding
the halting inputs. Over ordinary integers all three
equations have negative answers for every prime on the
list, by the very same \(\Q_p\) argument.

\section[Descent for curves]{Descent for curves along a sequence of orders}
\label{sec:descent155}

For a geometrically integral affine curve \(C\) over a number
field \(F\), let \(\nu:\widetilde C\longrightarrow C\) be its
normalization. Write \(g\) for the genus of the smooth
projective completion of \(\widetilde C\) and \(s\) for the
number of geometric points removed from this completion.
We have \(s\ge1\). In a fixed affine embedding, \(C(B)\)
means the points with all coordinates in \(B\). The equations
may have coefficients in \(F\). Integrality always concerns the
original coordinates.

\begin{theorem}\label{th:descent155}
Let \(F\subset E\) be number fields and \(B\) an order in
\(F\). Assume \(g\le1\). If \((g,s)=(0,1)\), assume in
addition that every geometric affine singular point has a
preimage under \(\nu\) defined over the field of that point
over \(F\). Then
\begin{equation}\label{eq:descent155}
 C(B)\ne\varnothing\quad\Longleftrightarrow\quad
 C(B+m\mathcal O_E)\ne\varnothing
                     \quad\text{for every integer }m\ge1 .
\end{equation}
Existence over any one order is decidable, uniformly in these
data. On a negative input one can find a failing \(m\).
When \(g=1\) or \(s\ge3\), one can find \(m\) for which
the two sets of points agree and list all of them.
\end{theorem}

\begin{proof}
Only the implication to the left needs proof. Take points
\(P_n\in C(B+n!\mathcal O_E)\). For any number field
\(M\supset E\), a fixed coordinate belonging to
\(B+n!\mathcal O_M\) for unbounded \(n\) belongs to \(B\),
as in Lemma~\ref{lem:order154}. Thus a point occurring
infinitely often suffices. We may restrict to a subsequence
of smooth points since the singular locus is finite. These
points have unique lifts to \(\widetilde C(E)\).

All geometric operations used here can be performed over
number fields. In particular one can normalize the projective
closure, compute its genus and find the inverse images of
the hyperplane at infinity and the affine singular points.
Alternatively, for genus zero and one one can search over
finite extensions for a birational parametrization by a line
or a smooth Weierstrass model. The rational maps and the two
inverse identities are checked by polynomial arithmetic.
The poles of the original coordinates on that model give
precisely the missing points. For genus zero with one missing
point a parametrization exists over \(F\), since that point
is rational.

\paragraph{Finite lists.}
For \(g=1\) take a birational plane projection by two
integral linear combinations of the coordinates. One may
choose a nonconstant combination first and then a primitive
element for the resulting separable function field extension.
Integer combinations suffice by avoidance of finitely many
proper linear subspaces. The inverse rational map can be
found by search. Apply Schmidt's height bound
\cite[Theorem~4]{Schmidt155} over \(E\) to the plane
equation. It gives a finite computable list of possible
integral images. Each fibre is finite and computable since
the first function is nonconstant. This argument requires
no known rational point on the curve.

For \(g=0,\ s\ge3\), pass to a finite extension splitting
the missing points and use a coordinate sending three of
them to \(0,1,\infty\). The four functions \(t,1/t,1-t\)
and \(1/(1-t)\) are regular on the affine normalization.
Each satisfies a monic equation over the affine coordinate
ring, by finiteness of normalization. These equations can
also be found by enumeration. Outside the finite set of
primes in their denominators the four values are integral
at lifts of integral smooth points. Hence \(t\) and \(1-t\)
are \(S\)-units for an effective finite \(S\) containing
the archimedean places. The effective unit equation
\cite{Units155} gives a finite list.

In both cases add the singular points and test the original
coordinates. In the finite list of \(\mathcal O_E\)-points,
each point outside \(B\) is excluded by some factorial
modulus. A single sufficiently divisible modulus excludes
all of them. Testing the finite list finds one.

\paragraph{One missing point in genus zero.}
The affine normalization is \(\mathbb A^1_F\), and the map
to \(C\) is given by polynomials \(f_j(t)\) over \(F\).
There is a positive integer \(D\) such that \(Dt\) is
integral whenever the \(f_j(t)\) are integral, in any
number field extension. Indeed multiply a monic dependence
equation for \(t\) by \(D\) to the power of its degree,
choosing \(D\) to clear its coefficients. For points in
one order test the singular points directly. For the
others write \(t=u/D\), with \(u\in\mathcal O_F\).
Choose \(c\) with \(c\mathcal O_F\subset B\), and \(d\)
clearing all coefficients of \(f_j(u/D)\) as polynomials
in \(u\). Membership of all the values in \(B\) depends
only on \(u\bmod cd\mathcal O_F\). Every successful
residue class gives infinitely many parameters.

For descent take a subsequence on which \(Dt_n\) converges
in \(\prod_{w\text{ finite}}\mathcal O_{E_w}\). At every
rational prime \(p\) the limit of the point coordinates
lies in \(B_p=B\otimes\Z_p\), since their differences
from that compact set tend to zero. For each \(v\mid p\)
of \(F\) let \(P_v\) be its component. It has a parameter
\(t_v\) in \(F_v\). For smooth \(P_v\) use the unique lift.
For a singular \(P_v\) use the specified branch over its
field of definition embedded in \(F_v\). In either case
\(Dt_v\) is integral. These parameters need not equal
the limits of the original parameters. Choose a single
\(u\in\mathcal O_F\) congruent to \(Dt_v\) modulo \(cd\)
at all \(v\mid cd\). At each \(p\mid cd\) the new point
differs from the limiting tuple by elements of
\(c(\mathcal O_F\otimes\Z_p)\), so it belongs to \(B_p\)
coordinatewise. At other primes the order is maximal and
the values integral. Intersecting the lattices yields a
point in \(C(B)\).

\paragraph{Two missing points in genus zero.}
Choose a finite Galois extension \(M/F\) containing \(E\)
that splits the normalization, both missing points and
all affine singularities and their inverse images.
The normalization over \(M\) is the multiplicative group,
with coordinate \(t\) and map \(f(t)\) given by Laurent
polynomials. As above \(Dt,D/t\) are integral at the
lifts for a single positive integer \(D\). The ideals
of \(Dt\) therefore divide \((D^2)\). After passing to
a subsequence,
\[
                t_n=t_0\epsilon_n,\qquad
                \epsilon_n\in G=\mathcal O_M^\times .
\]
Take a further subsequence on which the units converge
in the product of the finite local unit groups. Write
\(\tau=(\tau_w)_w\) for the limit of \(t_n\). It is a
finite idele, and convergence also holds in the finite
idele topology since the valuations are fixed. At every
\(p\) the limit \(f(\tau)\) belongs to the image of
\(B_p\) in the product over \(w\mid p\), coordinatewise.

For \(\sigma\in\operatorname{Gal}(M/F)\), the conjugate
map \({}^\sigma f\) is another normalization map. Thus
\[
          {}^\sigma f(u)=f(a_\sigma u^{s_\sigma}),
       \qquad a_\sigma\in M^\times,\quad s_\sigma=\pm1 .
\]
This uses the automorphisms of the twice punctured line.
Write \(\sigma\tau\) for the action on ideles, including
the permutation of places. Since \(f(\tau)\) is invariant,
\[
     f(\tau)=f(a_\sigma(\sigma\tau)^{s_\sigma}),\qquad
     r_\sigma=\frac{a_\sigma(\sigma\tau)^{s_\sigma}}{\tau}.
\]
At every finite place \(r_\sigma\) equals one or a ratio
of parameters over the same singular point. These form one
finite subset of \(M^\times\), independent of the place.

Here we use Liu and Xu \cite[Theorem~5.7]{LX155}.
For a finite closed subset \(Z\) of a torus over \(M\),
the intersection of the finite adelic closure of the
rational points of the torus with \(Z\) evaluated on
finite adeles consists of the diagonal points of \(Z(M)\).
Apply this to the multiplicative group and the finite
set just found. Each \(r_\sigma\) is a limit of global
elements, hence a single diagonal element. If any of
these is different from one, every component of \(\tau\)
lies above a singular point. Applying the same theorem
to this finite set of parameters shows that \(\tau\)
itself is diagonal. The coordinates of \(f(\tau)\) are
then in \(B\), by invariance and membership in all \(B_p\).

Suppose instead that all the ratios equal one. A sufficient
condition for \(f(t_0\epsilon)\) to lie in \(F\) is
\begin{equation}\label{eq:unit155}
  \frac{(\sigma\epsilon)^{s_\sigma}}{\epsilon}
    =\frac{t_0}{a_\sigma(\sigma t_0)^{s_\sigma}}
   \qquad\text{for every }\sigma .
\end{equation}
It is necessary for a smooth image. Each target is a unit,
by equality at the limiting local units. Choose \(q=cd\)
where \(c\mathcal O_F\subset B\) and \(d\) clears the
coefficients of \(f(t_0 U)\) as Laurent polynomials.
Fix a residue class of \(\epsilon_n\) modulo \(q\)
occurring infinitely often. The joint left side of
\eqref{eq:unit155} maps this coset to a coset of a
subgroup in a finite power of \(G\). It is closed for
finite congruences by Chevalley's theorem, as in
Lemma~\ref{lem:order154}. The targets are in its closure
and hence attained there. The point recovered from such
a unit is in \(F\) and agrees with a tuple from \(B\)
modulo \(c\mathcal O_M\), by comparison with a sufficiently
late \(P_n\) in the same class. It lies in \(C(B)\).

Finally, for the decision over one order list singular
points directly. For smooth points enumerate principal
ideal divisors of \((D^2)\), dividing a generator by \(D\)
to obtain each possible \(t_0\) up to units. Compute
\(a_\sigma,s_\sigma\) by comparing the rational maps,
using the birational inverse of \(f\). Solve
\eqref{eq:unit155} by integer linear algebra in unit
exponents and torsion, rejecting nonunit targets.
In each solution coset test the finitely many attainable
residues modulo \(q\) as in Lemma~\ref{lem:order154}.
Any point obtained is valid even if singular.
This completes the decision for every order in
\eqref{eq:descent155}. Searching over \(m\) now proves
the assertion on negative inputs.
\end{proof}

\section[The exceptional curves]{The exceptional curves for binary cubics and ternary systems}
\label{sec:class155}

Here a curve is geometrically integral unless components
are mentioned. A node is split if both points of the
normalization above it are rational over the field of
definition of the node. A puncture means a geometric point
missing from the smooth projective model, counted without
multiplicity.

\begin{theorem}\label{th:class155}
There is a choice of the decidable ring \(R_*\) in
Theorems~\ref{th:threshold154} and~\ref{th:quadric154}
with all the following properties.
\begin{enumerate}
\item For affine curves over \(K\) of genus zero or one,
existence over \(R_*\) is decidable under the branch
hypothesis of Theorem~\ref{th:descent155}. This hypothesis
is imposed only for a rational curve with one puncture.
For genus one or at least three punctures in this range
one can list the entire finite set of \(R_*\)-points.
\item For one integer polynomial in two variables of degree
at most three, existence over \(R_*\) is decidable outside
the following class. The curve is a geometrically integral
cubic with one puncture and a nonsplit affine node whose
coordinates are not both in \(\Z\).
\item For a finite system of integer polynomials in three
variables of degree at most two and with no nonconstant
common factor, existence over \(R_*\) is decidable outside
the following class. Its zero set contains a geometrically
integral degree-four curve with one puncture and a nonsplit
affine node whose coordinates are not all in \(\Z\).
\end{enumerate}
Both exceptional classes have many-one complete existence
problems. In each class this already holds with the same
fixed pair of conjugate branches over \(\Q(\sqrt{-1})\)
in the parametrization and no singular point in the ring.
\end{theorem}

\begin{proof}
Choose the tower of Theorem~\ref{th:prime155}. In the
induction of Theorem~\ref{th:threshold154} retain all
requirements of Theorem~\ref{th:quadric154}. Add an
enumeration of the curves in (i) together with their
affine embeddings, allowing coefficients from \(K\).
The data can be specified by finite lists of polynomials
over the finite layers. Absolute primality and dimension
can be tested by polynomial ideal algorithms. The geometric
data in Theorem~\ref{th:descent155} can be found over finite
extensions. In testing the branch condition, there is a
small point about the base field. A branch rational over
the field of a geometric point over \(K\) is already
rational over the field of that point over some \(K_j\).
Indeed its coordinates use only finitely many coefficients
of \(K\). There are only finitely many singular points.
Dovetail the tests at all finite stages, recording also
a stage over which the hypothesis holds. Alternatively
one can include this stage and the maps in the enumeration.
The condition persists after scalar extension.

At step \(j\) attend to the entries among the first \(j+1\)
whose recorded stage is at most \(j\). Test existence in \(B_j\). For a negative
answer require divisibility of \(m_j\) by the modulus
in Theorem~\ref{th:descent155}, applied to
\(K_j\subset K_{j+1}\). In the finite-list cases require
equality of the two point sets even on affirmative inputs.
All requirements persist under further divisibility.
Once a curve is attended to, its answer or finite list
therefore remains unchanged. Given a curve satisfying the
hypotheses, one can find an entry for its equations by
search, then compute to a stage attending to it.
The previous decisions and intersection equalities
continue to hold. This proves (i).

For (ii) and (iii) work with reduced components. Isolated
geometric points are computable and membership in \(R_*\)
is decidable. A curve component not defined over \(K\)
can contribute a \(K\)-point only at an intersection with
a distinct conjugate. Test all pairwise intersections,
which are finite. To decide whether a component is defined
over \(K\), test the coefficients of its reduced
Gr\"obner basis for membership in \(K\). This works by
uniqueness of that basis and descent. The same procedure
works on any input of dimension at most one when each
remaining component satisfies (i).

For a plane cubic the arithmetic genus is one, and lower
degrees present only smooth rational components. An integral
singular plane cubic has just one singular point, rational
over the base, with delta invariant one. Such a curve has
a single geometric branch there or an ordinary node.
Indeed in the completed normalization the quotient by the
completed local ring has dimension one. With two branches
the equality of constant terms already accounts for this
dimension, giving the ordinary node. Three or more branches
would require at least two conditions. A unique geometric
branch is rational over the point in characteristic zero.
If the singularity lies at infinity no condition is imposed.
A rational affine singularity with integral coordinates
gives an immediate solution. Finally the quadratic field
of a nonsplit rational node stays quadratic over \(K\).
By the subfield argument in Section~\ref{sec:hereditary153}
with \(F=\Q\) and \(n=1\), every nontrivial finite
subfield of \(K\) contains a factor of degree at least six.
This proves (ii), including reducible polynomials after
the component tests. The zero and constant cases are direct.

For (iii) remove zero equations and dispose of constants.
Choose one nonzero equation and a rational linear combination
of the others sharing no geometric factor with it. Such a
combination exists by avoidance of finitely many linear
subspaces, since a geometric common factor of all equations
would give a rational one by conjugation. Homogenize both
to their actual degrees. They have no common surface at
infinity, so their projective intersection has degree at
most four and contains the closures of all affine curve
components. A planar component has degree at most two by
restriction to its plane. A nonplanar one of degree at most
three is a smooth rational cubic. For detail, the hyperplane
bundle pulled back to its normalization has at least four
sections. For degree at most three Clifford's inequality
rules out speciality, and Riemann--Roch forces degree three
and genus zero. The four sections are the complete system
of degree three on the projective line, hence embed it.

A degree-four component exhausts the complete intersection
of two quadrics. It occurs with multiplicity one, and the
intersection is reduced since a complete intersection is
unmixed and here generically reduced. Its arithmetic genus
is one by the Koszul resolution. It is defined over \(\Q\)
by uniqueness. The same delta-invariant argument as for
cubics applies. This proves (iii).

For hardness in (ii) use \(C_p\) in \eqref{eq:three155}.
Its normalization is the affine line by \eqref{eq:par155},
since \(t\) is integral over the coordinate ring and is
recovered birationally. The preimages of the node are
\(t=\pm\sqrt{-1}\). For (iii) use precisely two quadrics,
\begin{equation}\label{eq:ci155}
          Z=(5Y-1)^2,\qquad X^2+(5Y-1)^2=p(5Y-1)Z .
\end{equation}
Eliminating \(Z\) gives an isomorphism on affine points
over every ring. In projective coordinates \([X:U:Z:T]\)
with \(U=5Y-T\), the equations become
\(ZT=U^2,\ X^2=U(pZ-U)\). They have no common factor
and only the point \([0:0:1:0]\) at infinity.
In the chart \(Z=1\) eliminate \(T\). The derivative
with respect to \(U\) at the point is nonzero. The
intersection is an integral quartic, since its affine part
is integral and no component lies at infinity. The point
at infinity is smooth and is the only puncture. The
affine node has \(Y=1/5\). Thus both restricted families
give the asserted reductions. The exceptional classes are
recognizable by finite algebraic calculations and solutions
can be enumerated, giving the upper bounds.
\end{proof}

\begin{example}\label{ex:compare155}
Replacing \(5Y-1\) by \(5Y\) in \(C_p\) gives a node at
the origin and an affirmative answer for every \(p\).
Replacing \(X^2+(5Y-1)^2\) instead by \(X^2-(5Y-1)^2\)
keeps the node outside the ring but splits its branches.
The parameter now satisfies \(t^2-1=p(5Y-1)\).
For \(p\equiv-1\bmod40\) we would need \(t^2\equiv2\bmod5\)
over \(\Z\). Over an order the residue calculation takes
place in the finite ring of the proof of
Theorem~\ref{th:descent155}. In either case the split node
supplies a rational branch at every place where the
limiting point is singular.
\end{example}

\paragraph{Higher genus.}
The following implication isolates the external input
needed to remove the genus bound. Assume that the rational
points on smooth projective curves of genus at least two
can be listed effectively and uniformly over number
fields. Apply that algorithm to the smooth completion
of the normalization over \(E\), then retain the affine
images and test singular points separately. This gives
the same finite-list argument as in
Theorem~\ref{th:descent155}. Adding these tests to the
construction gives a ring with (i) in all genera, under
that assumption. For the proposed effective Mordell input
via explicit number field \(abc\), see
\cite[Corollaries~8.4 and~8.5]{Elk155} and the separate
formal verification record \cite{ABC155}. We use the
implication here only conditionally. None of the cubic,
quadratic or genus-one assertions above depends on it.

\section[Residue rings and normalization]{Residue rings before and after integral closure}
\label{sec:res155}

Each \(C_p\) in \eqref{eq:three155} is isomorphic over
\(\Q\) to the \emph{same} affine curve,
\[
                 A^2+B^2=B^3,\qquad
                 A=pX,\quad B=p(5Y-1).
\]
The inverse uses division by \(p\). We identify precisely
where the modular obstruction occurs.

\begin{theorem}\label{th:res155}
The ring \(R_*\) of Theorem~\ref{th:class155} can be
chosen so that the full first-order theory of
\(R_*/nR_*\), with parameters given by representatives
in \(R_*\), is decidable uniformly in \(n\ge1\).
In its integral closure \(\mathcal O_K\), even the single
test
\begin{equation}\label{eq:res155}
          t^2=-1\quad\text{in }\mathcal O_K/p\mathcal O_K
\end{equation}
is many-one complete as \(p\) ranges over primes
\(-1\bmod 40\). For each such \(p\) this test is equivalent
to \(C_p(R_*)\ne\varnothing\). For all the primes on
the encoding list \(p_i'\), the test over \(R_*/p_i'R_*\)
itself always has a negative answer.
\end{theorem}

\begin{proof}
If \(C_p\) has a point, its parameter in \eqref{eq:par155}
belongs to \(K\) and is integral over \(R_*\), so gives
\eqref{eq:res155}. Conversely a representative of a
solution to \eqref{eq:res155}, together with the quotient
\((t^2+1)/p\), belongs to the integers of some finite
layer \(H=K_j\). At every completion over \(p\) Hensel's
lemma gives a square root of \(-1\). The Chinese remainder
argument in Theorem~\ref{th:prime155} gives a point over
\(R_*\). This proves equivalence for the whole progression.
The computable sequence in that theorem gives hardness,
and enumerating the two algebraic integers gives the upper
bound. The integral closure is \(\mathcal O_K\) since
\(\Z\subset R_*\subset\mathcal O_K\) and \(K\) is its
fraction field.

In the construction impose also \((j+1)!\,c_j\mid m_j\)
where \(c_j\mathcal O_{K_j}\subseteq B_j\). This is
compatible with all previous requirements. In addition
make \(m_j\) divisible by every encoding prime scheduled
at stages \(v\le j+1\), a computable finite list. For a
prime \(p=p_i'\) scheduled at \(v\), the earlier field
\(K_{v-1}\) splits completely at \(p\). Every element
of the union is congruent modulo \(p\mathcal O_K\)
to an element of \(B_{v-1}\) by the added divisibilities.
Reducing at any prime over \(p\) therefore gives a unital
map \(R_*/pR_*\longrightarrow\mathbb F_p\). Since
\(p\equiv3\bmod4\), this proves the final assertion. Write
\(O_j=\mathcal O_{K_j}\). For given \(n>1\) and a
finite list of parameters take \(j\ge n\) with all
parameters in \(B_j\). For \(i\ge j\), split
\[
           O_{i+1}=O_i\oplus P_i
\]
as \(O_i\)-modules. Indeed the quotient is torsion-free
by integral closedness, hence projective over the Dedekind
domain \(O_i\). Since \(m_i O_i\subseteq B_i\), this gives
an additive decomposition, also linear over \(B_j\),
\[
          R_*=B_j\oplus\bigoplus_{i\ge j}m_i P_i .
\]
All products of two elements of the second summand belong
to \(nR_*\). For indices \(i\le k\) the product lies in
\(m_i m_k O_{k+1}\subseteq n m_k O_{k+1}\).
Therefore the quotient ring is the direct sum
\begin{equation}\label{eq:split155}
        A\oplus V,\qquad A=B_j/nB_j,\qquad
        V\simeq (O_j/n O_j)^{(\mathbb N)},
\end{equation}
where the product is \((a,v)(b,w)=(ab,aw+bv)\).
Here \(A\) acts through its natural map to \(O_j/n O_j\).
In fact each \(P_i\) is finite projective of positive
constant rank over \(O_j\). Its reduction modulo \(n\)
is free of that rank since \(O_j/n O_j\) is a finite
product of local rings. Multiplication by \(m_i\)
identifies it before reduction with \(m_iP_i\) as a module.
There are infinitely many summands.

The ring \eqref{eq:split155} is infinite for \(n>1\).
The finite rings \(A\) and \(D=O_j/nO_j\) and their map are
effective.
In evaluating a formula, suppose all elements already
assigned have their \(V\)-coordinates supported in the
first \(k\) positions. The named parameters start with
\(k=0\). For the next quantifier
it suffices to try \(A\) and the first \(k+|D|\)
positions of \(V\). Indeed, beyond \(k\), subtracting one
coordinate from another with the same entry eliminates a
repetition. Permutations move the remaining entries to
the next \(|D|\) positions. These invertible \(D\)-linear
operations induce ring automorphisms of \eqref{eq:split155}
fixing the earlier assignments. Every extension is therefore
equivalent to one in the finite search. Recursion through
the formula decides its truth. The case \(n=1\) is immediate.
\end{proof}

One may even allow a nonzero modulus \(\alpha\in R_*\).
Find an integer \(n>0\) in \(\alpha R_*\), for example
the absolute constant coefficient of its minimal polynomial.
Interpret \(R_*/\alpha R_*\) in \(R_*/nR_*\) by identifying
elements whose difference is a multiple of \(\alpha\).
The same argument works for any nonzero finitely generated
ideal given by generators.

This explains why solving \eqref{eq:res155} over
\(R_*/pR_*\) would lose the reduction. The parameter
\(X/(5Y-1)\) need only be integral over the order.
Membership in the order is a separate requirement.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.

\begingroup\small
\begin{thebibliography}{99}
\bibitem{DPR} M. Davis, H. Putnam and J. Robinson.
\href{https://doi.org/10.2307/1970289}{The decision problem for exponential Diophantine equations}.
\emph{Ann. of Math.} (2) \textbf{74} (1961), 425--436.
\bibitem{Mat} Yu. V. Matiyasevich.
\href{https://doi.org/10.1070/IM1971v005n01ABEH001004}{Diophantine representation of enumerable predicates}.
\emph{Math. USSR-Izv.} \textbf{5} (1971), 1--28.
\bibitem{SX} Z.-W. Sun and J. Xie.
\href{https://hexagonmath.org/pdf/2612.00568v1}{On Hilbert's tenth problem with 4 or 5 unknowns}.
Hexagon preprint 2612.00568v1, 6 December 2026.
\bibitem{Shlap153}A. Shlapentokh.
\href{https://arxiv.org/abs/0705.4324}{Rings of algebraic numbers in infinite extensions of \(\Q\) and elliptic curves retaining their rank}.
arXiv:0705.4324.
\bibitem{Conrad153}B. Conrad.
\href{https://math.stanford.edu/~conrad/vigregroup/vigre05/mb.pdf}{Overview of Moret-Bailly's theorem on global points}.
Expository notes.
\bibitem{Kadets153}B. Kadets.
\href{https://arxiv.org/abs/2207.13637}{Galois specialization to symmetric points and the inverse Galois problem up to \(S_n\)}.
arXiv:2207.13637.
\bibitem{SerreSim153}J.-P. Serre, \emph{Topics in Galois Theory}, second edition,
Research Notes in Mathematics \textbf{1}, A K Peters,
Wellesley, MA, 2008.
\bibitem{CFT153}J. S. Milne.
\href{https://www.jmilne.org/math/CourseNotes/cft.html}{Class field theory}.
Course notes, version 4.03, Chapters V and VII.
\bibitem{Tsen153}The Stacks Project Authors.
\href{https://stacks.math.columbia.edu/tag/03RD}{Tsen's theorem}.
The Stacks Project, Tag 03RD.
\bibitem{Ganz153}D. Ganz.
\href{https://hexagonmath.org/pdf/2612.00860v1}{The decidability frontier of Diophantine problems}.
Hexagon preprint 2612.00860v1, December 2026.
\bibitem{Chev154}
K. Conrad.
\href{https://kconrad.math.uconn.edu/blurbs/gradnumthy/chevalleyunit.pdf}{The congruence subgroup problem for units}.
Expository notes, Theorem~1.

\bibitem{Cohen154}
H. Cohen.
\href{https://doi.org/10.1007/978-3-662-02945-9}{A course in computational algebraic number theory}.
Graduate Texts in Mathematics \textbf{138}, Springer, 1993.

\bibitem{CTX154}
J.-L. Colliot-Th\'el\`ene and F. Xu.
\href{https://arxiv.org/abs/0712.1957}{Brauer--Manin obstruction for integral points of homogeneous spaces and representation by integral quadratic forms}.
arXiv:0712.1957, Theorems~6.1 and 6.3.

\bibitem{Schmidt155} W. M. Schmidt.
\href{https://www.numdam.org/article/CM_1992__81_1_33_0.pdf}{Integer points on curves of genus 1}.
\emph{Compositio Math.} \textbf{81} (1992), 33--59.

\bibitem{Units155} A. Alvarado, A. Koutsianas, B. Malmskog,
C. Rasmussen, C. Vincent and M. West.
\href{https://arxiv.org/abs/1903.00977}{A robust implementation
for solving the \(S\)-unit equation and several applications}.
arXiv:1903.00977v5, 2020.

\bibitem{LX155} Q. Liu and F. Xu.
\href{https://arxiv.org/abs/1405.1988}{Very strong approximation for certain algebraic varieties}.
arXiv:1405.1988v2, 2014.

\bibitem{Elk155} Claude Fable 5.2 (Anthropic).
\href{https://hexagonmath.org/pdf/2612.00908v1}{An explicit form
of Elkies's radical inequality for algebraic points of curves,
with applications of Alp\"oge's announced abc inequalities to
effective Mordell and Vojta's inequality}.
Hexagon 2612.00908v1, 2026.

\bibitem{ABC155} A. Sutherland.
\href{https://math.mit.edu/~drew/abc-lean/}{Lean verification
of lsernau/abc-lean}. Verification record for commit
\texttt{6b1a33c1a329}, 20 December 2026.

\end{thebibliography}
\endgroup
\end{document}